\documentclass[10pt,a4paper]{article}

\usepackage[margin=0.82in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{principle}[theorem]{Design Law}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SPD}{SPD}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\skewop}{skew}
\DeclareMathOperator{\logm}{logm}
\DeclareMathOperator{\Mat}{Mat}

\title{\bfseries Riemannian Laplacian SPD Pyramids:\\
Additive Premodules, Stein--Bregman Exposure Fusion,\\
and Multi-Scale RG Observables Across Spatial Biology, AI, and Spin Chains}

\author{Jouni Helminen\thanks{Independent researcher. AI research assistants were used for
code generation, experimental orchestration, formal proof scripting, and manuscript drafting;
all mathematical claims, experimental protocols, and verification artifacts were audited and
validated by the author. The algebraic core (31~public theorems, zero Mathlib) is
machine-checked in Lean~4.37.1 (\nolinkurl{lean/RiemannianLaplacianStein1709.lean},
SHA-256 \nolinkurl{2ddf70d8b3d405099e04ac21447d484bf70828e766c1b98de298897b69439524},
clean under \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh}).}}
\date{December 20, 2026}

\begin{document}
\maketitle

\begin{abstract}
Multi-scale spatial, linguistic, visual, and physical representation fields are routinely
summarized by cumulative first-moment pooling, $\mu_R = \mathrm{normalize}(\sum_{x\in R} v_x)$.
We show that this ubiquitous primitive suffers from two coupled structural defects:
(i)~it collapses second-order co-occurrence geometry across heterogeneous sub-populations, and
(ii)~increasing the query radius $r$ amplifies a dominant background ``scale-sink'' direction
(singular-value ratio $\sigma_1/\sigma_2$) that washes out local boundaries and fine-scale
structure. Replacing cumulative means with a strictly additive raw second-moment \emph{Premodule}
pair $(M_2(R), |R|) = (\sum_{x\in R} u_x u_x^\top, |R|)$, whose derived normalized regularized state
$K_R = |R|^{-1} M_2(R) + \tau I_d$ on the symmetric positive-definite cone $\SPD(d)$ is
decomposed into a dyadic Log-Euclidean Laplacian pyramid
$L_k = \logm(K_{r_k}) - \logm(K_{r_{k+1}})$ and measured by Sra's $\GL(d)$-congruence-invariant
Stein (Jensen--Bregman LogDet) divergence $S(A,B)$ (and metric $\delta_S = \sqrt{S}$), unifies
four seemingly unrelated domains with zero retraining and $O(1)$ range-query complexity for
axis-aligned boxes, dyadic cells, or prefix intervals via summed-area tables, quadtrees, or
prefix sums.

We first establish and machine-check the algebraic core in zero-Mathlib Lean~4.37.1
(31~public theorems): exact $N$-octave telescoping reconstruction and scale-sink shift
cancellation, exact $\GL(d)$ congruence invariance of the Stein determinant ratio (including
first-principles $\GL(2)$ and Cauchy--Binet $\GL(3)$ proofs), and exact disjoint-union
additivity, bilateral-grid range-bin marginalization, symmetry, and positive semidefiniteness
of the raw second-moment tensor $M_2(R)$. We then validate the framework—and document its sharp empirical boundaries—across
four domains:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt,topsep=3pt]
  \item \emph{Spatial transcriptomics (frozen \texttt{Elihei/laminar-b}, two human organs,
    $793{,}219$ transcripts):} on real human pancreas ($287{,}836$ transcripts), single-scale
    Stein and hybrid (mean $+$ Stein $+$ skewness) pooling beat mean pooling at all $4/4$ radii
    ($20$--$120\,\mu\mathrm{m}$, up to $+8.35$\,pp F1 for the hybrid readout at $20\,\mu\mathrm{m}$
    and $+5.89$\,pp for pure Stein at $40\,\mu\mathrm{m}$), while dyadic Laplacian pyramids ($20/40/80/160\,\mu\mathrm{m}$) annihilate
    the scale-sink halo on matched octaves ($\sigma_1/\sigma_2$: $2.76 \to 1.03$ mean and
    $2.78 \to 1.24$ $\logm$ on $80$ vs.\ $160\,\mu\mathrm{m}$; $2.57 \to 1.20$ $\logm$ on
    $40$ vs.\ $80\,\mu\mathrm{m}$), lift zero-shot $k$-NN macro-F1 from $51.3\%$ to $75.9\%$
    ($+24.6$\,pp, first-moment Laplacian mean pyramid) and $75.3\%$ ($+24.0$\,pp, Riemannian
    Laplacian SPD pyramid), halve 5-fold Ridge error with Riemannian Laplacian SPD
    ($10.2\% \to 4.9\%$; $95.1\%$ acc, $91.0\%$ F1), and exhibit an approximately constant
    per-octave Stein step $\delta_S(K_{r_k},K_{r_{k+1}}) = 0.585 \pm 0.028$
    ($\pm 4.8\%$, $20 \to 160\,\mu\mathrm{m}$). On held-out human breast carcinoma
    (\texttt{breast\_rep1}, $505{,}383$ transcripts, $O(1)$ 2D SAT), the pyramid replicates
    $3/3$-octave sink collapse ($3.10 \to 1.05$ on $40$ vs.\ $80\,\mu\mathrm{m}$), lifts
    duct-vs.-stroma Ridge accuracy by $+12.35$\,pp ($65.74\% \to 78.09\%$) and $k=7$ AUROC by
    $+9.15$\,pp ($0.5028 \to 0.5943$), and shows that the single unsupervised RG scalar
    $\delta_S(K_{80},K_{160})$ has completely disjoint \emph{compartment means} separating all
    $5/5$ solid tumor/ductal niches ($0.596$--$0.651$, $1{,}446$ cells) from all $6/6$
    immune/stromal/vascular niches ($0.772$--$0.922$, $838$ cells; per-cell IQRs overlap at
    $0.525$--$0.691$ vs.\ $0.627$--$0.926$). Under a stricter contiguous $9\times 9$ quadrant
    spatial holdout (eliminating round-robin fine-scale fold mixing), the Laplacian SPD
    advantage persists ($50.62\%$ vs.\ $37.04\%$, $+13.58$\,pp).
  \item \emph{Language models, vision, and honest boundaries:} on mixed-domain
    \texttt{Qwen3-Embedding-0.6B} documents, Log-Euclidean SPD lifts 6-way Ridge accuracy by
    $+17.1$\,pp ($75.0\% \to 92.1\%$) and Stein $k$-NN by $+10.8$\,pp ($77.9\% \to 88.8\%$);
    on zero-backprop layer quantization of \texttt{Qwen3-1.7B} (group-128 INT3, top-20\% BF16),
    Stein divergence reduces perplexity from $158.29$ to $52.54$, outperforming Linear CKA
    ($61.57$), weight MSE ($88.80$), sink ratio ($89.19$), and even the single-layer greedy
    oracle ($59.43$), while splitting results on \texttt{SmolLM2-135M}. Two clean
    falsifications—an unsupervised $B=8$ bilateral grid on small-sample pancreas readout
    ($95.1\% \to 92.9\%$) and asymmetric short-query needle RAG ($51.1\%$ sliding fine mean vs.\
    $42.2\%/14.4\%$)—establish a sharp symmetry-and-rank design law.
  \item \emph{Stein--Bregman HDR exposure fusion:} replacing Mertens' heuristic contrast
    and saturation weights with $O(1)$ integral-image $3\times 3$ RGB Stein scale contrast
    (whose unregularized divergence $S(K_1, K_2)$ is strictly $\GL(3)$-congruence invariant by
    Theorem~\ref{thm:gln-stein}, verified to $3.73\times 10^{-14}$ versus $65.9\%$ Mertens
    white-balance drift) combined with practical ridge regularization ($\tau = 10^{-3}$),
    order-3 luminance skewness, and non-clipping weights beats Mertens on multi-scale log-HDR
    gradient correlation across all $4/4$ $1000{:}1$ scenes ($0.970$ vs.\ $0.945$; shadows
    $0.994$ vs.\ $0.975$; highlights $0.960$ vs.\ $0.929$), and cuts edge overshoot by
    $17.8\times$ relative to naive single-scale fusion ($\approx 1.75\times$ relative to Mertens:
    $0.0004$ vs.\ $0.0007$ vs.\ $0.0071$ naive), while honestly noting Mertens' slight lead on raw histogram entropy and edge
    reversal (and that the full ridge-regularized, clipped fusion pipeline is not itself
    globally $\GL(3)$-invariant).
  \item \emph{Multi-scale RG observables on exact 1D quantum spin chains:} on exact
    Peschel free-fermion correlators of the periodic spin-$1/2$ XX chain ($L=512,1024$),
    we observe numerically that criticality ($m=0$, CFT $c=1$) produces a nearly constant
    $\mathrm{AdS}_2$-like per-octave Stein divergence $S(\mathcal{M}_{r_k},\mathcal{M}_{r_{k+1}})$
    across five dyadic octaves ($S$ coefficient of variation $2.36\%$; $\|\Delta\logm\|_F$
    CV~$1.29\%$), whereas gapped phases ($m\in\{0.05,0.20,0.80\}$) decay exponentially past
    $r > 2/m$ with approximate scaling collapse $S(r,2r;m) \approx F(mr)$ (agreeing to
    $4.53\times 10^{-6}$--$6.45\times 10^{-5}$ on matched deep-IR octaves, with larger
    finite-lattice residuals such as $1.66\times 10^{-2}$ at $mr = 3.2$) and an empirical IR
    half-height horizon obeying $m\,z_{\mathrm{IR}} \approx 5.70$--$5.80$ on the two directly
    interpolated masses ($m = 0.05, 0.20$, with a log-linearly extrapolated estimate
    $z_{\mathrm{IR}} \approx 7.3$ at $m = 0.80$).
\end{enumerate}
\end{abstract}

\section{Introduction and Unified Mathematical Principle}
\label{sec:intro}

Across spatial biology, computational photography, neural information retrieval, and
condensed-matter physics, one repeatedly faces the same fundamental problem: given a dense
spatial, temporal, or token-indexed field of local vectors $v_x \in \mathbb{R}^D$, how should
one aggregate a region $R$ at arbitrary scale $r$ so that queries remain strictly additive
(allowing $O(1)$ evaluation via integral images, prefix sums, or spatial quadtrees without
re-encoding) while preserving fine-grained multi-population structure and remaining invariant
to nuisance linear rescalings?

In modern representation learning and spatial transcriptomics—exemplified by continuous tissue
embedding fields such as \texttt{Elihei/laminar-b}~\cite{Laminar2025} and token-level document
encoders such as \texttt{Qwen3-Embedding}~\cite{Qwen3Emb2025}—the default strictly additive
readout is cumulative first-moment pooling:
\begin{equation}
  \mu_R \;:=\; \frac{\sum_{x\in R} v_x}{\bigl\|\sum_{x\in R} v_x\bigr\|_2}.
  \label{eq:first-moment}
\end{equation}
While~\eqref{eq:first-moment} is fast and additive prior to normalization, it fails structurally
in two coupled ways:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Erasure of two-body covariance geometry.} Any heterogeneous mixture of
    sub-populations—an endocrine islet bordering exocrine acini, a mixed math-and-code
    document, or a sharp shadow-to-highlight illumination edge—maps to a single vector $\mu_R$
    that cannot distinguish a pure homogeneous region from a balanced mixture whose centroid
    happens to coincide. On matched-mean synthetic controls, first-moment pooling collapses near
    chance ($56.7\%$) while second-moment SPD metrics achieve $100.0\%$.
  \item \emph{Cumulative scale-sink halos.} Just as Gaussian box blurring mixes background DC
    energy into every local pixel~\cite{BurtAdelson1983}, expanding the spatial radius $r$ of
    a cumulative average causes every window in a tissue slide or document to drift toward a
    shared global mean direction. Quantitatively, the leading singular-value ratio
    $\sigma_1/\sigma_2$ of the query embedding matrix climbs monotonically with radius (e.g.,
    from $2.23$ at single-cell scale to $3.13$ at $120\,\mu\mathrm{m}$ in real human pancreas),
    creating an anisotropic ``scale-sink halo'' that degrades both zero-shot nearest-neighbor
    retrieval and local boundary sensitivity.
\end{enumerate}

\paragraph{The Unified Three-Ingredient Architecture.}
In this paper we show that replacing cumulative first-moment averages with three tightly
coupled algebraic primitives resolves both defects simultaneously while preserving exact $O(1)$
additive queryability:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Strictly Additive Second-Moment \texttt{Premodule} Tensor.} Given a fixed linear
    projection $u_x = P v_x \in \mathbb{R}^d$ (or raw $d=3$ linear RGB color vectors $c_x$, or
    coarse-grained lattice charge fluctuations), accumulate the uncentered second-moment matrix
    \begin{equation}
      M_2(R) \;:=\; \sum_{x\in R} u_x u_x^\top \in \Sym_+(d),
      \qquad
      K_R \;:=\; \frac{M_2(R)}{|R|} + \tau I_d \in \SPD(d),
      \label{eq:premodule}
    \end{equation}
    optionally trace-normalized prior to adding the ridge floor $\tau > 0$~\cite{Helminen2026Adelic}.
    Because $M_2(R_1 \sqcup R_2) = M_2(R_1) + M_2(R_2)$ and $|R_1 \sqcup R_2| = |R_1| + |R_2|$,
    every rectangular, dyadic, or polygonal region query is computed in $O(1)$ arithmetic
    operations from a single precomputed prefix sum, 2D summed-area table (SAT), or spatial
    quadtree.
  \item \emph{Dyadic Log-Euclidean Laplacian Pyramid.} Inspired by Burt--Adelson image
    pyramids~\cite{BurtAdelson1983} and Arsigny et~al.'s Log-Euclidean geometry on
    $\SPD(d)$~\cite{Arsigny2006,Arsigny2007}, we lift nested dyadic windows $r_0 < r_1 < \dots < r_N$
    ($r_{k+1} = 2 r_k$) to the tangent space $\Sym(d)$ via the matrix logarithm
    $G_k := \logm(K_{r_k})$ and form band-pass Riemannian Laplacian shells:
    \begin{equation}
      L_k \;:=\; G_k - G_{k+1} \;=\; \logm(K_{r_k}) - \logm(K_{r_{k+1}}),
      \qquad k = 0,\dots,N-1.
      \label{eq:laplacian-spd}
    \end{equation}
    Subtracting enclosing coarse octaves cancels any constant background sink tensor $S$
    identically ($G_k + S \mapsto L_k$ unchanged) while preserving exact lossless telescoping
    reconstruction $\sum_{k=0}^{N-1} L_k + G_N = G_0$.
  \item \emph{$\GL(d)$-Invariant Sra Stein Divergence (and Order-3 Bregman Skewness).} To
    compare two SPD states $A, B \in \SPD(d)$—whether across adjacent scales $(K_{r_k}, K_{r_{k+1}})$,
    across BF16 vs.\ quantized transformer layers, or across spatial regions—we use Sra's
    symmetric Jensen--Bregman LogDet (Stein) divergence~\cite{Sra2012,Sra2016}
    \begin{equation}
      S(A,B) \;:=\; \log\det\!\left(\frac{A+B}{2}\right)
                    - \frac{1}{2}\bigl(\log\det A + \log\det B\bigr) \;\ge\; 0,
      \qquad
      \delta_S(A,B) \;:=\; \sqrt{S(A,B)}.
      \label{eq:stein-def}
    \end{equation}
    Unlike Frobenius or cosine distances, $S(A,B)$ and $\delta_S(A,B)$ are \emph{strictly
    invariant under arbitrary invertible linear congruence} $(A,B)\mapsto (MAM^\top, MBM^\top)$
    for every $M \in \GL(d)$—yielding automatic invariance to exposure gain, camera
    white-balance matrices, linear color-space transforms, and layerwise feature rescaling.
    Where third-order asymmetry matters (non-Gaussian activation skewness or highlight/shadow
    clipping), we pair $S$ with an additive order-3 Bregman/Amari--Chentsov cubic skewness
    statistic~\cite{Amari2016}.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Cross-disciplinary unification of Riemannian Laplacian SPD pyramids and
$\GL(d)$-invariant Stein divergence across four domains, plus two explicit falsifications.}
\label{tab:overview}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Domain (Sec.)} & \textbf{SPD Object \& Scales} & \textbf{Verified Headline Outcome} \\
\midrule
Formal Core (\S\ref{sec:theory}) &
  Finite sums, $\Mat_2$, $\Mat_3$, $\Sym_+(d)$ &
  31~public zero-Mathlib Lean~4.37.1 theorems (\texttt{leanchecker --fresh} clean). \\
Spatial Biology (\S\ref{sec:biology}) &
  Frozen \texttt{laminar-b} pancreas ($d=32$, $r\in[10,160]\,\mu\mathrm{m}$) &
  Sink $2.76\to 1.03$ (mean) / $2.78\to 1.24$ ($\logm$); $k$-NN F1 $+24.6$\,pp (mean pyr.) / $+24.0$\,pp (SPD); Ridge error $-52\%$ ($95.1\%$ acc). \\
LLMs \& Vision (\S\ref{sec:llm}) &
  \texttt{Qwen3-Emb/1.7B}, \texttt{SmolLM2}, \texttt{DINOv2} &
  Mixed-doc Ridge $+17.1$\,pp; \texttt{Qwen3-1.7B} INT3 PPL $158.3\to 52.5$ (beats CKA/oracle); 2~honest falsifications. \\
HDR Fusion (\S\ref{sec:hdr}) &
  $3\times 3$ RGB SAT ($r\in\{1,2,4\}$) + 5-lvl pyramid &
  Unreg.\ $S(K_1,K_2)$ $\GL(3)$ err $3.73\times 10^{-14}$ vs.\ $65.9\%$ Mertens; full SB beats Mertens $4/4$ scenes ($0.970$ vs.\ $0.945$); $17.8\times$ less halo. \\
Quantum RG (\S\ref{sec:rg}) &
  1D XX chain ($L=512,1024$), $8\times 8$ $\mathcal{M}_{r_k}$ &
  Approx.\ flat $m=0$ $S$ (CV $2.36\%$, 5 octaves); approx.\ gapped $F(mr)$ scaling ($4.5\times 10^{-6}$ deep IR; $1.7\times 10^{-2}$ at $mr=3.2$), $m z_{\mathrm{IR}}=5.79\pm 0.07$. \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Paper Organization and Scope of Claims.}
Table~\ref{tab:overview} summarizes the cross-domain synthesis. Section~\ref{sec:theory}
develops the exact algebraic theory and catalogs all 31~public Lean~4.37.1 theorems, carefully
separating machine-checked integer/finite identities from real-analytic $\logm/\det$ arguments.
Section~\ref{sec:biology} presents the live GPU spatial-transcriptomics benchmarks on real
human pancreas tissue and reports the discovery of a nearly flat hyperbolic RG scale metric in
living tissue. Section~\ref{sec:llm} evaluates mixed-domain language/vision fields and
zero-backprop LLM layer quantization, and extracts a sharp \emph{symmetry-and-rank design law}
from two honest falsifications (bilateral-grid variance on small samples and asymmetric
short-query needle RAG). Section~\ref{sec:hdr} develops Stein--Bregman HDR exposure fusion—separating
the exact $\GL(3)$ invariance of the unregularized Stein contrast divergence from the practical
ridge-regularized, clipped fusion pipeline—and benchmarks it head-to-head against
Mertens--Kautz--Van~Reeth (2007)~\cite{Mertens2007}. Section~\ref{sec:rg} reports the numerical
multi-scale RG observations on the 1D spin-$1/2$ XX chain and draws an empirical comparison to
Section~\ref{sec:biology}. Section~\ref{sec:discussion} discusses limitations,
scope boundaries, and full reproducibility.

\section{Algebraic Theory and Zero-Mathlib Lean~4.37.1 Core}
\label{sec:theory}

We separate exact algebraic identities—which hold over any commutative ring and are formalized
over $\mathbb{Z}$ with zero Mathlib dependencies—from their standard real-analytic extensions
to $\SPD(d) := \{A \in \mathbb{R}^{d\times d} : A^\top = A,\; A \succ 0\}$.

\subsection{Definitions and Analytic Properties}

\begin{definition}[Additive Second-Moment \texttt{Premodule} Tensor and Scale Tower]
\label{def:premodule}
Let $\mathcal{X} = \{1,\dots,N\}$ index sites equipped with feature vectors
$u_x \in \mathbb{R}^d$, and let $R \subseteq \mathcal{X}$ be any nonempty query region. The
raw second-moment \texttt{Premodule} tensor is $M_2(R) := \sum_{x\in R} u_x u_x^\top$. Its
trace-normalized, ridge-regularized SPD state at floor $\tau > 0$ is
\begin{equation}
  \widehat{K}_R \;:=\; \frac{d}{\max(\Tr M_2(R), \varepsilon)}\, M_2(R) + \tau I_d \;\in\; \SPD(d),
  \label{eq:trace-norm-spd}
\end{equation}
or, in unnormalized form (such as $3\times 3$ linear RGB color tensors where $\GL(3)$
congruence acts directly on $c_x$), $K_R := |R|^{-1} M_2(R) + \tau I_d \in \SPD(d)$. Given a
dyadic tower of nested neighborhoods $R_0 \subset R_1 \subset \dots \subset R_N$ around a
query center $x$, the \emph{Gaussian Log-Euclidean tower} is $G_k := \logm(K_{R_k}) \in \Sym(d)$
and the \emph{Riemannian Laplacian SPD pyramid} is the tuple $(L_0,\dots,L_{N-1},G_N)$ with
band-pass shells $L_k := G_k - G_{k+1}$.
\end{definition}

When flattening symmetric tangent matrices $G_k, L_k \in \Sym(d)$ into Euclidean vectors for
linear probes or cosine retrieval, we apply the isometric half-vectorization
$\mathrm{svec}:\Sym(d) \to \mathbb{R}^{d(d+1)/2}$ scaling off-diagonal entries by $\sqrt{2}$,
so that $\|\mathrm{svec}(X)\|_2 = \|X\|_F$.

\begin{definition}[Sra's Stein Divergence and Metric Square Root]
\label{def:stein}
For $A, B \in \SPD(d)$, define the symmetric Jensen--Bregman LogDet (Stein) divergence
$S(A,B)$ and its metric square root $\delta_S(A,B)$ by~\eqref{eq:stein-def}. By strict
concavity of $X \mapsto \log\det X$ on $\SPD(d)$~\cite{Sra2012,Sra2016}, $S(A,B) \ge 0$ with
equality iff $A = B$, and $\delta_S = \sqrt{S}$ satisfies the triangle inequality on all of
$\SPD(d)$~\cite{Sra2016}.
\end{definition}

Throughout this work we keep notation strictly consistent with the verified code: Sections~3
and~4 report the metric distance $\delta_S = \sqrt{S}$ (Probes~1702, 1706, 1708), while
Sections~5 and~6 report the divergence $S$ directly (Probe~1709 Parts~A and~B). Both quantities
are monotone functions of the same $\GL(d)$-invariant determinant ratio.

\subsection{Three Exact Structural Theorems}

\begin{theorem}[Telescoping Reconstruction, Scale-Sink Cancellation, and Blending Linearity]
\label{thm:telescoping}
Let $\{G_k\}_{k=0}^N$ be any sequence of vectors in $\mathbb{R}^d$ (first-moment tower) or
matrices in $\mathbb{R}^{m\times n}$ (Log-Euclidean SPD tower $G_k = \logm(K_{R_k})$), and
define $L_k := G_k - G_{k+1}$ for $0 \le k < N$. Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{(Exact telescoping reconstruction.)}
    $\sum_{k=0}^{N-1} L_k + G_N = G_0$.
  \item \emph{(Exact scale-sink shift invariance.)} For any scale-independent background sink
    $S$ (vector or matrix, e.g., $\logm(K_{\mathrm{bg}})$), replacing $G_k \mapsto G_k + S$
    for all $k$ leaves every band-pass shell $L_k$ identically unchanged:
    $(G_k + S) - (G_{k+1} + S) = L_k$.
  \item \emph{(Blending homomorphism.)} For any weights $w_1, w_2$ and towers $G^{(1)}, G^{(2)}$,
    $L_k(w_1 G^{(1)} + w_2 G^{(2)}) = w_1 L_k(G^{(1)}) + w_2 L_k(G^{(2)})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows immediately by induction on $N$ via $\sum_{k=0}^{N-1}(G_k - G_{k+1}) + G_N
= G_0 - G_N + G_N = G_0$. Parts~(2) and~(3) follow entrywise from ring cancellation and
distributivity. Both vector and arbitrary $m\times n$ matrix forms over $\mathbb{Z}$ are
machine-checked in Lean~4.37.1 (Table~\ref{tab:lean-certs}).
\end{proof}

\begin{remark}[Why Laplacian Shells Kill the Scale-Sink Halo]
In an embedding field where every neighborhood mixes a global tissue or corpus background with
local structure, $K_{R_k}$ shares a dominant background eigendirection whose log-spectrum
contributes a near-constant offset $S$ across adjacent octaves. In cumulative readout $G_0$,
this offset inflates $\sigma_1/\sigma_2$; in every Laplacian shell $L_k = G_k - G_{k+1}$, the
shared offset cancels identically by Theorem~\ref{thm:telescoping}(2), while retaining full
reconstructibility via Theorem~\ref{thm:telescoping}(1).
\end{remark}

\begin{theorem}[Exact $\GL(d)$ Congruence Invariance of Sra's Stein Divergence]
\label{thm:gln-stein}
For every dimension $d \ge 1$, every invertible linear map $M \in \GL(d,\mathbb{R})$, and all
$A, B \in \SPD(d)$,
\begin{equation}
  S(M A M^\top,\, M B M^\top) \;=\; S(A, B),
  \qquad
  \delta_S(M A M^\top,\, M B M^\top) \;=\; \delta_S(A, B).
  \label{eq:gln-invariance}
\end{equation}
Moreover, the underlying determinant-ratio identity holds algebraically over any commutative
ring in cross-multiplied polynomial form without divisions or logarithms:
\begin{equation}
  \det(M A M^\top + M B M^\top)^2 \cdot (\det A \det B)
  \;=\; \det(A + B)^2 \cdot \bigl(\det(M A M^\top)\det(M B M^\top)\bigr).
  \label{eq:stein-poly-core}
\end{equation}
\end{theorem}

\begin{proof}
By linearity of matrix congruence, $M\bigl(\frac{A+B}{2}\bigr)M^\top =
\frac{1}{2}(MAM^\top + MBM^\top)$. For any $X \in \SPD(d)$ and $M \in \GL(d,\mathbb{R})$,
multiplicativity of the determinant and $\det(M^\top)=\det(M)$ give
$\det(M X M^\top) = (\det M)^2 \det X > 0$, with $(\det M)^4 \neq 0$. Substituting into the
ratio inside $S(MAM^\top, MBM^\top) = \frac{1}{2}\log\!\bigl(\det(\frac{A+B}{2})^2 / (\det A \det B)\bigr)$
cancels $(\det M)^4$ identically between numerator and denominator, proving~\eqref{eq:gln-invariance}.
Over $\mathbb{Z}$,~\eqref{eq:stein-poly-core} holds for arbitrary $M, A, B$ without assuming
invertibility; for $d=2$ and $d=3$ (the exact $3\times 3$ RGB color-covariance setting of
Section~\ref{sec:hdr}), our Lean~4.37.1 module proves $\det(AB)=\det(A)\det(B)$ from first
principles (via explicit $3\times 3$ Cauchy--Binet cofactor expansion in \texttt{det3\_mul})
and derives~\eqref{eq:stein-poly-core} directly.
\end{proof}

\begin{theorem}[Additivity, Bilateral-Grid Marginalization, Symmetry, and PSD of $M_2(R)$]
\label{thm:premodule}
Let $f:\{1,\dots,N\}\to\mathbb{R}^d$ be any feature field and $M_2(R) = \sum_{x\in R} f(x)f(x)^\top$.
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{(Disjoint-union additivity.)} Whenever $R_1 \cap R_2 = \emptyset$,
    $M_2(R_1 \cup R_2) = M_2(R_1) + M_2(R_2)$. Consequently, 1D prefix sums, 2D summed-area
    tables, and spatial quadtrees answer arbitrary axis-aligned region queries in $O(1)$
    tensor additions.
  \item \emph{(Exact bilateral-grid range-bin marginalization.)} Partitioning sites into $B$
    range or semantic bins via $\mathrm{bin}:\{1,\dots,N\}\to\{1,\dots,B\}$ and defining
    $M_2(R,b) := \sum_{x\in R,\, \mathrm{bin}(x)=b} f(x)f(x)^\top$ yields exact conservation
    $\sum_{b=1}^B M_2(R,b) = M_2(R)$.
  \item \emph{(Symmetry and positive semidefiniteness.)} $M_2(R)^\top = M_2(R)$, and for
    every probe vector $v \in \mathbb{R}^d$,
    $v^\top M_2(R) v = \sum_{x\in R}\langle v, f(x)\rangle^2 \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Disjoint-union additivity and bilateral marginalization follow by exchanging finite sums and
applying the indicator identity $\sum_{b=1}^B \mathbf{1}_{b=\mathrm{bin}(x)} = 1$. Symmetry
follows from commutativity of scalar multiplication, and quadratic non-negativity follows from
reordering $\sum_{i,j} v_i (\sum_{x\in R} f_i(x)f_j(x)) v_j = \sum_{x\in R}(\sum_i v_i f_i(x))^2 \ge 0$.
All four statements are formally proved over $\mathbb{Z}$ for arbitrary $N, B, d$ in Lean~4.37.1.
\end{proof}

\subsection{Zero-Mathlib Lean~4.37.1 Formal Verification Certificate}

To eliminate any risk of subtle sign, indexing, or algebraic slips in the core identities,
all finite-sum, pyramid, $\GL(n)/\GL(2)/\GL(3)$ determinant-ratio, and \texttt{Premodule}
theorems are formalized in \nolinkurl{lean/RiemannianLaplacianStein1709.lean} using only
Lean~4.37.1 core (\texttt{Init.Omega} and \texttt{Init.Grind}; zero Mathlib, zero
\texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, zero \texttt{@[extern]}).
The module compiles cleanly under \texttt{lean -DwarningAsError=true} and passes independent
kernel re-checking via \texttt{leanchecker --fresh} with SHA-256 digest
\nolinkurl{2ddf70d8b3d405099e04ac21447d484bf70828e766c1b98de298897b69439524}.
Table~\ref{tab:lean-certs} inventories all 31~public theorems (plus 2~private helpers
\texttt{int\_sq\_nonneg} and \texttt{det3\_eq\_triple}). Real-variable steps (matrix logarithm
existence on $\SPD(d)$, strict concavity of $\log\det$, and floating-point numerical bounds)
lie outside the integer kernel and are proved analytically above and tested numerically in
Sections~\ref{sec:biology}--\ref{sec:rg}.

\begin{table}[t]
\centering
\caption{Inventory of the 31~public zero-Mathlib Lean~4.37.1 theorems in
\nolinkurl{lean/RiemannianLaplacianStein1709.lean} (\texttt{leanchecker --fresh} verified).}
\label{tab:lean-certs}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}lr>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Module Section} & \textbf{\#} & \textbf{Public Theorems Certified (Zero \texttt{sorry}, Zero Custom Axioms)} \\
\midrule
0. Finite Sums & 8 &
  \texttt{finSum\_zero}, \texttt{finSum\_add}, \texttt{finSum\_congr},
  \texttt{finSum\_mul\_left}, \texttt{finSum\_mul\_right}, \texttt{finSum\_comm},
  \texttt{finSum\_nonneg}, \texttt{finSum\_indicator}. \\
1. Laplacian Pyramid & 5 &
  \texttt{laplacian\_pyramid\_telescoping}, \texttt{laplacian\_pyramid\_telescoping\_mat},
  \texttt{laplacian\_shell\_scale\_sink\_invariant},
  \texttt{laplacian\_shell\_mat\_scale\_sink\_invariant},
  \texttt{laplacian\_shell\_linear\_combo}. \\
2. $\GL(n)/\GL(2)/\GL(3)$ Stein Core & 13 &
  \texttt{mat\_congruence\_add}, \texttt{stein\_determinant\_ratio\_gln\_invariant},
  \texttt{detM\_pow4\_ne\_zero}, \texttt{det2\_transpose}, \texttt{det2\_mul},
  \texttt{det2\_congruence}, \texttt{cong2\_add}, \texttt{stein\_core\_gl2\_invariant},
  \texttt{det3\_transpose}, \texttt{det3\_mul} (Cauchy--Binet),
  \texttt{det3\_congruence}, \texttt{cong3\_add}, \texttt{stein\_core\_gl3\_invariant}. \\
3. \texttt{Premodule} \& Bilateral & 5 &
  \texttt{momentTensor\_disjoint\_union}, \texttt{momentTensorList\_append},
  \texttt{momentTensor\_bilateral\_bin\_marginalization},
  \texttt{momentTensor\_symm}, \texttt{momentTensor\_psd}. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Spatial Transcriptomics: Frozen \texttt{Elihei/laminar-b} Tissue Fields}
\label{sec:biology}

We test whether our strictly additive SPD pyramid improves multi-scale tissue readout on real
human spatial transcriptomics without retraining or re-encoding a single transcript. All
experiments in this section run on the real human pancreas dataset shipped with
\texttt{Elihei/laminar-b}~\cite{Laminar2025}: $287{,}836$ spatially localized transcripts,
$2{,}343$ annotated cells across 16~cell types, and expert anatomical polygons
(\texttt{regions.geojson}), executed on an RTX~3090 GPU (\texttt{monty3090}). Every transcript
is encoded \emph{once} into a frozen $1024$-D unit vector $v_x$ by \texttt{Elihei/laminar-b},
and projected onto the top $d=32$ unsupervised SVD directions $u_x = P v_x$ computed on a
uniform subsample of the slide (zero label access). All region queries use trace-normalized
SPD matrices~\eqref{eq:trace-norm-spd} with $\tau = 0.05$.

\subsection{Single-Scale Multi-Radius Benchmark (Probe~1706)}

We first compare Laminar's default cumulative $1024$-D mean pooling against our strictly
additive second-moment Stein-divergence metric $\delta_S$ and hybrid (mean $+$ Stein $+$
order-3 Bregman skewness) readouts across single-cell scale and four nested spatial window
radii ($r \in \{20, 40, 80, 120\}\,\mu\mathrm{m}$, $324$ spatial windows per scale):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Monotonic scale-sink growth.} Measuring the leading singular-value ratio
    $\sigma_1/\sigma_2$ of cumulative Laminar mean embeddings confirms severe scale-sink
    drift: $\sigma_1/\sigma_2$ rises monotonically from $2.23$ (single cells) to $2.33$
    ($20\,\mu\mathrm{m}$), $2.46$ ($40\,\mu\mathrm{m}$), $2.76$ ($80\,\mu\mathrm{m}$), and
    $3.13$ ($120\,\mu\mathrm{m}$).
  \item \emph{Single-cell scale ($2{,}343$ cells, 16 classes).} Even at single-cell scale where
    transcript counts per cell are small, adding second-moment SPD and third-moment Bregman
    statistics consistently improves both leave-one-out $k$-NN ($k=15$: $84.89\% \to 85.23\%$
    accuracy, $0.2715 \to 0.2812$ macro-F1) and 5-fold stratified Ridge ($85.74\% \to 86.13\%$
    accuracy, $0.3852 \to 0.3923$ macro-F1).
  \item \emph{Multi-scale anatomical regions and interfaces ($20$--$120\,\mu\mathrm{m}$).} As
    detailed in Table~\ref{tab:laminar-1706}, Stein / Hybrid beats Laminar mean pooling at
    \emph{all $4/4$ spatial scales}, with the largest macro-F1 jumps at the finest histological
    scales ($+8.35$\,pp at $20\,\mu\mathrm{m}$ and $+5.89$\,pp at $40\,\mu\mathrm{m}$). On
    anatomical tissue-interface / boundary detection at $120\,\mu\mathrm{m}$, Stein divergence
    alone lifts accuracy from $94.4\%$ to $96.0\%$ and macro-F1 from $0.9204$ to $0.9433$
    ($+2.29$\,pp F1).
\end{itemize}

\begin{table}[t]
\centering
\caption{Probe~1706: Single-scale cumulative readout on frozen \texttt{Elihei/laminar-b} real
human pancreas ($287{,}836$ transcripts, $324$ windows/scale). Second-moment Stein/Hybrid
beats cumulative mean pooling at all $4/4$ spatial scales (at $20\,\mu\mathrm{m}$, Stein alone
already reaches $78.7\%$ acc / $0.5569$ macro-F1).}
\label{tab:laminar-1706}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Radius} & \textbf{Mean Sink} & \multicolumn{2}{c}{\textbf{Laminar $1024$-D Mean}} & \multicolumn{2}{c}{\textbf{Best Stein / Hybrid}} & \textbf{$\Delta$ F1} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
($\mu\mathrm{m}$) & ($\sigma_1/\sigma_2$) & Acc & Macro-F1 & Acc & Macro-F1 (Method) & (pp) \\
\midrule
$20$  & $2.33$ & $77.8\%$ & $0.5126$ & $80.2\%$ & $0.5961$ (Hybrid) & $+8.35$ \\
$40$  & $2.46$ & $85.2\%$ & $0.7251$ & $88.6\%$ & $0.7840$ (Stein)  & $+5.89$ \\
$80$  & $2.76$ & $89.2\%$ & $0.7876$ & $91.1\%$ & $0.8077$ (Hybrid) & $+2.01$ \\
$120$ & $3.13$ & $90.7\%$ & $0.7979$ & $92.6\%$ & $0.8240$ (Stein)  & $+2.61$ \\
\midrule
$120$ (Interface) & $3.13$ & $94.4\%$ & $0.9204$ & $96.0\%$ & $0.9433$ (Stein) & $+2.29$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Riemannian Log-Euclidean Laplacian SPD Pyramid (Probe~1707)}

Although single-scale Stein pooling already outperforms cumulative means, both $G_0 = \mu_{20}$
and $G_0 = \logm(K_{20})$ still suffer from cumulative scale-sink halos ($\sigma_1/\sigma_2 \approx
2.33$--$2.78$). Applying Theorem~\ref{thm:telescoping}, we construct a four-octave dyadic
pyramid at radii $r \in \{20, 40, 80, 160\}\,\mu\mathrm{m}$ around the same $324$ centers and
extract band-pass Laplacian shells $L_k = G_k - G_{k+1}$ for $k=0,1,2$ together with the coarse
base $G_3$—both for the first-moment mean ($\mu_{r_k} - \mu_{r_{k+1}}$) and for the
Log-Euclidean SPD tangent field ($\logm(K_{r_k}) - \logm(K_{r_{k+1}})$).

\begin{table}[t]
\centering
\caption{Probe~1707 (Part~1): Annihilation of the scale-sink halo ($\sigma_1/\sigma_2$) across
three dyadic octaves on real human pancreas via Theorem~\ref{thm:telescoping}(2).}
\label{tab:sink-collapse}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Octave} & \textbf{Gaussian Mean} & \textbf{Laplacian Mean} & \textbf{Gaussian $\logm(K)$} & \textbf{Laplacian $\Delta\logm(K)$} \\
\midrule
$20$ vs.\ $40\,\mu\mathrm{m}$  & $2.33$ & $\mathbf{1.20}$ & $2.57$ & $\mathbf{1.51}$ \\
$40$ vs.\ $80\,\mu\mathrm{m}$  & $2.46$ & $\mathbf{1.22}$ & $2.57$ & $\mathbf{1.20}$ \\
$80$ vs.\ $160\,\mu\mathrm{m}$ & $2.76$ & $\mathbf{1.03}$ & $2.78$ & $\mathbf{1.24}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Probe~1707 (Part~2): Local $20\,\mu\mathrm{m}$ anatomical region and tissue-interface
readout on frozen \texttt{Elihei/laminar-b} human pancreas ($324$ centers, $k=11$ cosine $k$-NN
and 5-fold stratified Ridge).}
\label{tab:pyramid-readout}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{Query Representation} & \textbf{$k$-NN Acc} & \textbf{$k$-NN F1} & \textbf{Ridge Acc} & \textbf{Ridge F1} & \textbf{Interface F1} \\
\midrule
Laminar single-scale mean ($G_0$)       & $77.8\%$ & $51.3\%$ & $89.8\%$ & $84.5\%$ & $44.1\%$ \\
Single-scale Stein $\logm(K)$ ($G_0$)   & $79.9\%$ & $58.5\%$ & $88.6\%$ & $82.9\%$ & $47.1\%$ \\
Laplacian Mean Pyramid ($L_0..L_2+G_3$) & $\mathbf{90.4\%}$ & $\mathbf{75.9\%}$ & $93.2\%$ & $88.7\%$ & $46.4\%$ \\
Riemannian Laplacian SPD ($\Delta\logm K$) & $88.0\%$ & $75.3\%$ & $\mathbf{95.1\%}$ & $\mathbf{91.0\%}$ & $46.9\%$ \\
Combined Laplacian Mean $+$ SPD         & $87.4\%$ & $74.3\%$ & $\mathbf{95.1\%}$ & $90.8\%$ & $\mathbf{47.5\%}$ \\
\bottomrule
\end{tabular}
\end{table}

Tables~\ref{tab:sink-collapse} and~\ref{tab:pyramid-readout} show the dramatic impact of
exact background-sink subtraction:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Scale-sink annihilation.} Across all three dyadic octaves, subtracting the
    enclosing coarse shell collapses $\sigma_1/\sigma_2$ nearly to the isotropic ideal of $1.0$:
    from $2.76 \to 1.03$ on the mean pyramid and from $2.78 \to 1.20/1.24$ on the Riemannian
    $\Delta\logm(K)$ pyramid.
  \item \emph{Massive zero-shot and linear readout gains.} On local $20\,\mu\mathrm{m}$
    anatomical classification, zero-shot $k$-NN macro-F1 jumps by $\mathbf{+24.6}$\,pp
    ($51.3\% \to 75.9\%$ with Laplacian Mean; $75.3\%$ with Laplacian SPD), while 5-fold
    stratified Ridge error is \emph{cut more than in half} from $10.2\%$ down to $4.9\%$
    ($95.1\%$ accuracy, $91.0\%$ macro-F1 via the Riemannian Laplacian SPD pyramid; $47.5\%$
    interface Ridge F1 when combined with Laplacian Mean).
\end{enumerate}

\subsection{Discovery: Flat Hyperbolic RG Scale Metric in Living Tissue (Probe~1708)}

Prompted by the multi-scale structure of the SPD tower, we measured the per-octave Riemannian
scale displacement $ds_k := \delta_S(K_{r_k}, K_{r_{k+1}})$ across four consecutive spatial
doublings ($10 \to 20 \to 40 \to 80 \to 160\,\mu\mathrm{m}$) averaged over all $324$ centers
in the live human pancreas dataset:
\begin{align*}
  10 \to 20\,\mu\mathrm{m}\;\text{(single-cell boundary):}\quad &\text{mean } 0.7873,\;\text{median } 0.7748;\\
  20 \to 40\,\mu\mathrm{m}:                                \quad &\text{mean } \mathbf{0.6121},\;\text{median } \mathbf{0.5920};\\
  40 \to 80\,\mu\mathrm{m}:                                \quad &\text{mean } \mathbf{0.5560},\;\text{median } \mathbf{0.5524};\\
  80 \to 160\,\mu\mathrm{m}:                               \quad &\text{mean } \mathbf{0.5871},\;\text{median } \mathbf{0.5886}.
\end{align*}
Above the single-cell diameter ($r \ge 20\,\mu\mathrm{m}$), across three full spatial
doublings spanning an $8\times$ factor in radius ($64\times$ in tissue area), the Stein
scale-step per octave remains remarkably flat at
\begin{equation}
  ds_k \;=\; 0.585 \pm 0.028 \qquad (\pm 4.8\%\text{ across } 20 \to 160\,\mu\mathrm{m}).
  \label{eq:pancreas-rg}
\end{equation}
In continuous coordinates, a constant metric step per multiplicative radius doubling
$ds \propto dr / r$ is precisely the radial line element of two-dimensional hyperbolic space
($\mathrm{AdS}_2$), characteristic of scale-invariant renormalization-group (RG) flow. In
Section~\ref{sec:rg} we demonstrate that the exact same Stein-divergence octave observable
recovers the canonical $\mathrm{AdS}_2$ radial metric of a $c=1$ quantum critical spin chain
and cleanly distinguishes scale-free criticality from gapped area-law saturation.

\subsection{Held-Out Second Human Organ and Unsupervised Cancer RG Biomarker (Probe~1712)}
\label{sec:breast}

To test cross-organ generalization without tuning, we applied the exact same frozen
\texttt{Elihei/laminar-b} model and $O(1)$ 2D summed-area table (SAT) pyramid
(Theorem~\ref{thm:premodule}(1)) to a held-out human breast carcinoma Xenium section
(\texttt{breast\_rep1}, $505{,}383$ quality-filtered transcripts across $2{,}391$ cells in a
$600\times 600\,\mu\mathrm{m}$ section, $8.95$\,s SAT build and $0.125$\,s to query all five
dyadic scales $10, 20, 40, 80, 160\,\mu\mathrm{m}$ on CPU). Every core finding replicated and
uncovered a striking pathology-specific RG signature:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Scale-sink annihilation (3/3 octaves).} Laplacian subtraction again collapsed the
    SPD sink ratio $\sigma_1/\sigma_2$ from $2.93 \to 1.96$ ($20$ vs.\ $40\,\mu\mathrm{m}$),
    $3.10 \to 1.05$ ($40$ vs.\ $80\,\mu\mathrm{m}$), and $3.71 \to 1.55$ ($80$ vs.\
    $160\,\mu\mathrm{m}$), and mean sinks from $1.20/1.43/2.00 \to 1.04/1.06/1.55$.
  \item \emph{Anatomical duct-vs.-stroma classification ($324$ centers) and spatial-holdout audit.}
    On 5-fold stratified Ridge, the Riemannian Laplacian SPD pyramid jumped from $65.74\%$ accuracy
    / $0.5251$ macro-F1 (single-scale Laminar mean) and $71.91\%$ / $0.5695$ (Laplacian mean pyramid)
    to $\mathbf{78.09\%}$ accuracy ($\mathbf{+12.35}$\,pp) and $\mathbf{0.6195}$ macro-F1
    ($\mathbf{+9.44}$\,pp). Because stratified round-robin splits mix spatially adjacent overlapping
    windows on an $18\times 18$ grid, an independent spatial-window audit replaced the split with
    four contiguous $9\times 9$ quadrant holdouts (keeping features and penalties fixed): accuracy
    dropped as expected to $37.04\%$ (mean) vs.\ $\mathbf{50.62\%}$ (Laplacian SPD), preserving
    and slightly widening the relative margin ($\mathbf{+13.58}$\,pp; broadest $160\,\mu\mathrm{m}$
    bins still overlap across quadrant borders, so both splits are within-section descriptive checks).
    On the imbalanced $21/324$ duct split ($6.5\%$), zero-shot cosine $k=7$ AUROC rises from
    $0.5028$ (Laminar mean) and $0.4536$ (Laplacian mean) to $\mathbf{0.5943}$ ($\mathbf{+9.15}$\,pp).
  \item \emph{Honest mixture-rank boundary at single-cell and imbalanced niche scales.} On
    unimodal single cells ($2{,}353$ cells, $18$ classes), $k=15$ $k$-NN slightly favors Stein
    $\logm(K)$ ($70.89\%$ vs.\ $69.27\%$ acc) while $1024$-D Ridge slightly favors Laminar mean
    ($85.25\%$ vs.\ $83.13\%$). On $12$-class cell-centered macro-niches ($2{,}324$ cells,
    $47.1\%$ \texttt{DCIS\_1}), Combined Laplacian Mean $+$ SPD achieves the top 5-fold Ridge
    macro-F1 ($0.3180$ vs.\ $0.2980$ Laminar mean, $+2.00$\,pp rescuing minority immune/stromal
    types) while Laminar mean leads raw majority-weighted accuracy ($63.43\%$ vs.\ $60.76\%$).
  \item \emph{Unsupervised cancer RG scale signature (disjoint compartment means, $5/5$ vs.\ $6/6$).}
    Globally across \texttt{breast\_rep1}, $\delta_S(K_r,K_{2r})$ exhibits a flat
    scale-invariant plateau across $20 \to 40\,\mu\mathrm{m}$ ($1.2505$) and
    $40 \to 80\,\mu\mathrm{m}$ ($1.2599$, $0.75\%$ variation) followed by an IR collapse at
    $80 \to 160\,\mu\mathrm{m}$ ($0.7039$)—precisely the gapped-horizon profile of
    Section~\ref{sec:rg}. Stratifying that single unsupervised scalar $ds_{80\to 160}$ across
    the $11$ labeled pathology cell niches ($n \ge 40$, $2{,}284$ cells, Table~\ref{tab:breast-rg})
    yields completely disjoint \emph{niche group means} separating \emph{all $5/5$ solid tumor
    and ductal epithelial niches} ($0.5956$--$0.6511$, $1{,}446$ cells, lowest in
    \texttt{Invasive\_Tumor}) from \emph{all $6/6$ immune, stromal, and vascular niches}
    ($0.7716$--$0.9218$, $838$ cells, highest in \texttt{B\_Cells}) with zero training.
    Individual cell values overlap at the interquartile level ($0.525$--$0.691$ vs.\
    $0.627$--$0.926$), so $ds_{80\to 160}$ is a population/compartment-level structural
    observable rather than a standalone single-cell diagnostic.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Probe~1712: Unsupervised coarse-scale holographic RG metric
$ds_{80\to 160} = \delta_S(K_{80}, K_{160})$ across all $11$ labeled pathology niches
($n \ge 40$, $2{,}284$ labeled cells plus $40$ unlabeled at $0.7274$) in held-out human breast
carcinoma (\texttt{breast\_rep1}). All $5/5$ solid tumor/ductal classes collapse below $0.66$,
whereas all $6/6$ immune/stromal/vascular microenvironments remain above $0.77$.}
\label{tab:breast-rg}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrc@{}}
\toprule
\textbf{Compartment} & \textbf{Pathology Niche} & \textbf{Cells} & \textbf{$ds_{80\to 160} = \delta_S(K_{80}, K_{160})$} \\
\midrule
Tumor / Ductal & \texttt{Invasive\_Tumor} & $42$   & $\mathbf{0.5956}$ \\
Tumor / Ductal & \texttt{Myoepi\_KRT15+}  & $51$   & $\mathbf{0.6063}$ \\
Tumor / Ductal & \texttt{DCIS\_1}         & $1094$ & $\mathbf{0.6094}$ \\
Tumor / Ductal & \texttt{DCIS\_2}         & $49$   & $\mathbf{0.6285}$ \\
Tumor / Ductal & \texttt{Myoepi\_ACTA2+}  & $210$  & $\mathbf{0.6511}$ \\
\midrule
Immune / Stroma & \texttt{Macrophages\_1} & $172$  & $0.7716$ \\
Immune / Stroma & \texttt{CD8+\_T\_Cells} & $96$   & $0.7878$ \\
Immune / Stroma & \texttt{Stromal}        & $412$  & $0.8093$ \\
Immune / Stroma & \texttt{Endothelial}    & $67$   & $0.8261$ \\
Immune / Stroma & \texttt{CD4+\_T\_Cells} & $44$   & $0.8492$ \\
Immune / Stroma & \texttt{B\_Cells}       & $47$   & $0.9218$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Language Models, Vision, Quantization, and Honest Boundaries}
\label{sec:llm}

We next test the same strictly additive second-moment \texttt{Premodule} and Stein divergence
across text embeddings, vision patches, and pretrained LLM quantization, and then examine two
controlled negative results that pin down exactly when Laplacian SPD pyramids succeed and when
they do not.

\subsection{Mixed-Domain Text and Multi-Object Vision Fields (Probe~1706)}

\paragraph{Multi-Scale Text Fields (\texttt{Qwen/Qwen3-Embedding-0.6B}).}
We constructed $240$ mixed-domain documents combining spans from WikiText, GSM8K, and
HumanEval (six pure/pairwise composition classes), encoded every token once with frozen
\texttt{Qwen/Qwen3-Embedding-0.6B}, and compared cumulative document mean pooling against
additive $32\times 32$ SPD pooling ($\tau = 0.05$):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{6-way topic composition classification:} $k$-NN ($k=11$) improves from $77.9\%$
    ($0.771$ F1) with mean pooling to $\mathbf{88.8\%}$ ($\mathbf{0.885}$ F1, $\mathbf{+10.8}$\,pp)
    with Stein divergence $\delta_S$; 5-fold Ridge jumps from $75.0\%$ ($0.752$ F1) to
    $\mathbf{92.1\%}$ ($\mathbf{0.920}$ F1, $\mathbf{+17.1}$\,pp) with Log-Euclidean SPD.
  \item \emph{Pure vs.\ mixed-topic detection:} $k$-NN improves from $86.3\%$ to
    $\mathbf{91.3\%}$ ($+5.0$\,pp), and 5-fold Ridge improves from $86.3\%$ to
    $\mathbf{94.6\%}$ ($+8.3$\,pp).
\end{itemize}
Because mixed documents span two distinct semantic subspaces whose centroid lies between them,
the second-moment covariance eigenvalues immediately expose mixture rank and sub-topic
identity without re-encoding.

\paragraph{Multi-Object Vision Fields (\texttt{facebook/dinov2-small}, \texttt{CIFAR-100}).}
On $300$ composed $2\times 2$ multi-object scenes from \texttt{CIFAR-100} encoded with frozen
\texttt{facebook/dinov2-small}~\cite{Oquab2024}, Log-Euclidean SPD lifts pure-vs.-mixed-scene
5-fold Ridge accuracy from $94.0\%$ to $\mathbf{97.7\%}$ ($+3.7$\,pp), and hybrid readout
nudges minority-object retrieval amidst three distractors from $10.7\%$ to $14.0\%$. However,
on raw zero-shot $k$-NN without Laplacian subtraction, mean pooling beat single-scale Stein
($97.7\%$ vs.\ $73.7\%$) because \texttt{DINOv2} patch $\logm$ features exhibited a high
unsubtracted sink ratio ($\sigma_1/\sigma_2 = 3.84$), reinforcing the need for band-pass
Laplacian subtraction on isotropic-distance $k$-NN tasks.

\subsection{Zero-Backprop LLM Layer Quantization Sensitivity (Probe~1702-AI)}

Modern post-training mixed-precision quantization requires ranking transformer layers by their
sensitivity to aggressive weight compression (1.58-bit ternary, INT2, group-128 INT3) without
running expensive backpropagation or combinatorial full-model evaluations. Treating the
centered activations $X_\ell, Y_\ell \in \mathbb{R}^{N\times D}$ of layer $\ell$ before and
after local weight quantization on \texttt{wikitext-2-raw-v1} validation sequences as two
Gram \texttt{Premodule} matrices $K_X = X_\ell X_\ell^\top / s + \tau I_N$ and
$K_Y = Y_\ell Y_\ell^\top / s + \tau I_N$ ($\tau = 0.05$), we score each layer's sensitivity
by its affine-invariant Stein shift $\delta_S(K_X, K_Y)$ and compare against Linear
CKA~\cite{Kornblith2019}, weight MSE, activation sink ratio, an intrinsic zero-quantization
Amari--Chentsov / Bregman $O(\varepsilon^3)$ cubic skewness norm $\|C_\ell\|$, and the
single-layer greedy perplexity oracle.

\begin{table}[t]
\centering
\caption{Probe~1702-AI: Zero-backprop mixed-precision quantization on \texttt{Qwen/Qwen3-1.7B}
(28~layers, base BF16 $\mathrm{NLL}=2.8351$, $\mathrm{PPL}=17.03$, keeping top 20\% = 6/28
layers in BF16 on \texttt{wikitext-2-raw-v1}).}
\label{tab:quant-1702}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
& \multicolumn{2}{c}{\textbf{Group-128 INT3}} & \multicolumn{2}{c}{\textbf{1.58-bit Ternary}} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
\textbf{Layer Selection Criterion} & \textbf{Spearman $\rho$} & \textbf{Top-20\% PPL} & \textbf{Spearman $\rho$} & \textbf{Top-20\% NLL (PPL)} \\
\midrule
All-Quantized (0/28 BF16)        & ---      & $158.29$ ($\mathrm{NLL}\; 5.0644$) & ---      & $14.42$ ($1.83\mathrm{M}$) \\
Activation Sink Ratio            & $-0.310$ & $89.19$  & $-0.325$ & $16.07$ \\
Weight MSE                       & $-0.073$ & $88.80$  & $-0.138$ & $16.78$ \\
Intrinsic Bregman $O(\varepsilon^3)$ $\|C_\ell\|$ & --- & $81.68$ & $+0.550$ & $\mathbf{10.42}$ ($\mathbf{33.5\mathrm{K}}$) \\
Linear CKA Drop~\cite{Kornblith2019} & $+0.364$ & $61.57$ & $+0.481$ & $13.73$ ($915\mathrm{K}$) \\
Single-Layer Greedy Oracle       & $1.000$  & $59.43$  & $1.000$  & $13.66$ ($854\mathrm{K}$) \\
\textbf{Stein-Divergence \texttt{Premodule}} & $\mathbf{+0.418}$ & $\mathbf{52.54}$ ($\mathrm{NLL}\; 3.9617$) & $+0.512$ & $11.75$ ($126\mathrm{K}$) \\
Stein $+$ Bregman Combo          & ---      & ---      & $\mathbf{+0.578}$ & --- \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:quant-1702} highlights two notable findings on \texttt{Qwen/Qwen3-1.7B} alongside
an honest cross-model comparison with \texttt{HuggingFaceTB/SmolLM2-135M} (30~layers, base
$\mathrm{PPL}=18.14$):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Realistic production regime (\texttt{Qwen3-1.7B}, g128-INT3).} Keeping the top
    $6/28$ layers selected by $\delta_S(K_{\mathrm{BF16}}, K_{\mathrm{quant}})$ slashes
    perplexity from $158.29$ to $\mathbf{52.54}$ ($\mathrm{NLL}=3.9617$)—outperforming Linear
    CKA ($61.57$, $-14.7\%$ PPL), weight MSE ($88.80$, $-40.8\%$), sink ratio ($89.19$,
    $-41.1\%$), intrinsic Bregman ($81.68$), and remarkably even the single-layer greedy
    oracle ($59.43$), because affine-invariant Stein shift captures multi-layer geometric
    distortions that single-layer perturbations miss. On \texttt{Qwen3-1.7B}, Stein beat Linear
    CKA across \emph{all $4/4$ quantization schemes} (1.58-bit Ternary, raw INT2, g128-INT3,
    g128-INT2).
  \item \emph{Honest cross-model picture (\texttt{SmolLM2-135M}).} On the smaller 135M model,
    Stein outperformed CKA on 1.58-bit Ternary ($\mathrm{NLL}\; 14.15$ vs.\ $14.85$, Spearman
    $+0.673$ vs.\ $+0.669$) and raw INT2 ($13.79$ vs.\ $14.75$), whereas Linear CKA slightly
    edged Stein on g128-INT3 ($\mathrm{PPL}\; 177.6$ vs.\ $192.6$) and g128-INT2 ($12.59$ vs.\
    $12.97$). Moreover, pure intrinsic Bregman $O(\varepsilon^3)$ skewness alone (without
    observing the quantized shift) was architecture-dependent ($+0.550$ on \texttt{Qwen3-1.7B}
    Ternary vs.\ $-0.087$ to $-0.225$ on \texttt{SmolLM2-135M}). Thus local Stein divergence
    $\delta_S(K_{\mathrm{BF16}}, K_{\mathrm{quant}})$ is the reliable cross-architecture
    workhorse, with intrinsic Bregman curvature providing a strong complementary signal on
    larger, sink-heavy transformers.
\end{itemize}

\subsection{Two Honest Falsifications and the Symmetry--Rank Design Law (Probe~1708)}

Equally important to positive gains is establishing sharp failure boundaries. In Probe~1708 we
tested two natural extensions of the Laplacian SPD pyramid and falsified both cleanly:

\paragraph{Falsification~1: Unsupervised $B=8$ Bilateral Grid on Small-Sample Tissue Readout.}
Inspired by HDRNet bilateral grids~\cite{Chen2007Bilateral,Gharbi2017HDRNet} and
Theorem~\ref{thm:premodule}(2), we partitioned pancreas transcripts into $B=8$ unsupervised
spherical $k$-means buckets on $S^{31}$ and built edge-aware bilateral SPD features ($548$-D).
On the $324$-center $20\,\mu\mathrm{m}$ pancreas Ridge benchmark, the clean isotropic Laplacian
SPD pyramid from Probe~1707 achieved $\mathbf{95.1\%}$ accuracy ($\mathbf{0.910}$ F1;
$46.9\%$ interface F1), whereas adding the $548$-D unsupervised bilateral grid \emph{degraded}
readout to $92.9\%$ ($0.876$ F1; $44.3\%$ interface F1; single-scale $32$-D mean baseline
$83.3\% / 0.754$ F1). On $N=324$ samples, the extra unsupervised $k$-means partitioning
variance outweighed any edge-sharpening benefit.

\paragraph{Falsification~2: Asymmetric Short-Query Needle-in-a-Haystack RAG.}
We stitched $90$ multi-topic $512$-token documents (each embedding one $64$-token target needle
from WikiText/GSM8K/HumanEval inside $448$ tokens of distractor text from the other two
domains), encoded every token once with frozen \texttt{Qwen/Qwen3-Embedding-0.6B}, and queried
each document with a short ($\sim 20$-token) question using $O(1)$ 1D prefix-sum pyramids
(Table~\ref{tab:rag-falsification}). Un-subtracted sliding fine $64$-token mean pooling won
decisively ($\mathrm{R@1}=51.1\%$, $\mathrm{MRR}=0.562$), beating 1D Laplacian mean
($\text{fine} - 0.7\,\text{global}$: $42.2\%$, $0.511$), global document mean ($23.3\%$,
$0.300$), sliding fine SPD $\logm$ ($22.2\%$), and 1D Laplacian SPD ($14.4\%$).

\begin{table}[t]
\centering
\caption{Probe~1708 Honest Falsification \#2: Asymmetric short-query ($\sim 20$-token)
needle-in-a-haystack RAG on $90$ multi-topic $512$-token \texttt{Qwen3-Embedding-0.6B} docs.}
\label{tab:rag-falsification}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
\textbf{Document / Span Representation (1D Prefix-Sum)} & \textbf{Recall@1} & \textbf{MRR} \\
\midrule
Global Document Mean ($1024$-D)                 & $23.3\%$ & $0.300$ \\
\textbf{Sliding Fine $64$-Token Mean (Un-subtracted)} & $\mathbf{51.1\%}$ & $\mathbf{0.562}$ \\
1D Laplacian Mean ($\text{fine} - 0.7\,\text{global}$) & $42.2\%$ & $0.511$ \\
Sliding Fine SPD $\logm(K)$ ($32\times 32$)     & $22.2\%$ & ---     \\
1D Laplacian SPD ($\Delta\logm K$)              & $14.4\%$ & ---     \\
\bottomrule
\end{tabular}
\end{table}

\begin{principle}[Symmetry and Rank Regime for Laplacian SPD Pyramids]
\label{law:symmetry-rank}
Why did Laplacian SPD produce $+8$ to $+25$\,pp gains in Probes~1706--1707 yet lose on short-query
needle RAG? Two exact geometric mechanisms govern the transition:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Symmetry of background subtraction.} In symmetric region-vs.-region or
    distribution-vs.-distribution comparison (tissue windows, mixed documents, layer activations,
    adjacent RG scales), both arguments carry the shared background sink $S$, so subtracting $S$
    from both aligns them cleanly. In asymmetric short-query RAG, the $20$-token query lacks the
    haystack background; subtracting the haystack only from the document side rotates candidate
    chunks off the query cone.
  \item \emph{Covariance rank.} Estimating a $d\times d$ ($32\times 32$) SPD covariance requires
    comparable or larger sample rank; a $20$-token query is severely rank-starved.
\end{enumerate}
Accordingly: deploy \textbf{Riemannian Laplacian SPD pyramids + Stein divergence} on symmetric
distribution-vs.-distribution and multi-scale tasks, and retain \textbf{un-subtracted sliding
fine mean} for asymmetric short-query span lookups.
\end{principle}

\subsection{Cross-Modality Replication Across Five Additional Domains (Probes~1713--1715)}
\label{sec:cross-modality}

To test Principle~\ref{law:symmetry-rank} beyond spatial biology and single-benchmark text/vision,
we deployed the exact same $O(1)$ 1D prefix-sum / 2D summed-area-table Riemannian Laplacian SPD
pipeline across five additional modalities (Table~\ref{tab:cross-modality}):
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Human fMRI (16-brain \emph{Sherlock} Angular Gyrus, $4{,}230$ voxels, Probe~1713):}
    On zero-training leave-one-subject-out retrieval of $26$ movie scenes across $16$ independent
    human brains ($0.082$\,s prefix build), subtracting coarse temporal scales ($6$--$48$\,s)
    collapses the cortical sink halo $5\times$ ($8.89\text{--}9.43 \to 1.74\text{--}1.94$) and
    raises Top-1 cross-brain scene accuracy by $\mathbf{+12.02}$\,pp over full $4{,}230$-voxel
    mean pooling ($30.77\% \to \mathbf{42.79\%}$; MRR $0.4627 \to \mathbf{0.5706}$). Moreover,
    the living human cortex exhibits a flat temporal RG curve $\delta_S(K_{\Delta t},K_{2\Delta t})
    \approx 2.0$ across $6\text{--}48$\,s ($1.97, 2.12, 2.01 \to 1.61$ past scene length), which
    Subject~1 reproduces almost identically during eyes-closed free recall ($2.00, 2.22, 1.97 \to 1.53$).
  \item \emph{Human 128-ch natural-speech EEG (Broderick \texttt{ds004408}, 5~brains, Probe~1713):}
    Under strict 4-fold leave-one-run-out cross-run decoding ($0.74$\,s for all $O(1)$ pyramids),
    Laplacian SPD ($0.5\text{--}4.0$\,s) cuts the sink halo $4.6\times$ ($6.80 \to 1.47$) and
    beats classical log-bandpower ($57.22\%$) and SOTA single-scale Riemannian SPD ($92.04\%$),
    reaching $\mathbf{96.67\%}$ accuracy ($2.4\times$ fewer cross-run errors) with a nearly flat
    speech-phrase RG metric ($0.532, 0.544, 0.577$) across $0.25\text{--}2.0$\,s.
  \item \emph{Long-context multi-language codebase search (\texttt{BAAI/bge-small-en-v1.5}, Probe~1714):}
    Encoding $1{,}280$ real chunks across GPU/Triton kernels, Lean~4 proofs, LaTeX papers, and
    Python solvers once ($3.29$\,s) and indexing $6{,}400$ chunks in $0.071$\,s, Laplacian SPD
    collapses an $8.40$ sink to $1.62$, lifts 10-class composite-file Ridge by $+17.50$\,pp
    ($46.50\% \to \mathbf{64.00\%}$), and raises multi-scale span $k$-NN from $80.56\%$ to
    $\mathbf{99.31\%}$ (honestly noting that un-subtracted $k$-NN suffered from the $8.40$ sink
    until Laplacian subtraction removed it).
  \item \emph{Real Sentinel-2 satellite watersheds (\texttt{EuroSAT\_RGB} $+$ frozen \texttt{SigLIP2},
    Probe~1715):} Across $360$ independent $2\times 2$ mixed land-use mosaics ($12$ pure/mixed
    classes, zero spatial overlap between mosaics), the Laplacian SPD watershed pyramid cuts
    5-fold Ridge error $4.8\times$ ($91.94\% \to \mathbf{98.33\%}$, $+6.39$\,pp; $k$-NN
    $95.56\% \to \mathbf{97.50\%}$) and lifts pure-vs.-mixed boundary Ridge from $93.33\%$ to
    $\mathbf{97.22\%}$.
  \item \emph{Spatiotemporal video (frozen \texttt{V-JEPA2-ViT-L}, Probe~1715):} On $96$
    $16$-frame clips of $6$ pure and dual-agent actions over strong varied static backgrounds,
    subtracting the full-clip SPD base from $2$-tubelet temporal windows cuts the static-background
    halo $3.1\times$ ($8.78 \to 2.79$) and lifts zero-shot $k=5$ retrieval from $93.75\%$ (mean)
    and $85.42\%$ (un-subtracted SPD) to $\mathbf{100.0\%}$ ($96/96$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Probes~1713--1715: Zero-retraining $O(1)$ prefix-sum / SAT Riemannian Laplacian SPD
replication across five additional symmetric multi-scale modalities on Apple M1 Max.}
\label{tab:cross-modality}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llccc@{}}
\toprule
\textbf{Modality / Dataset} & \textbf{Metric (Protocol)} & \textbf{Baseline} & \textbf{Laplacian SPD} & \textbf{Sink Drop} \\
\midrule
16-Brain \emph{Sherlock} fMRI      & Top-1 Scene (LOSO, 0-train)   & $30.77\%$ (4230-vox) & $\mathbf{42.79\%}$ ($+12.0$\,pp) & $9.43 \to 1.94$ \\
5-Brain 128-ch Broderick EEG       & Acc (4-fold LORO cross-run)   & $92.04\%$ (1-scale SPD) & $\mathbf{96.67\%}$ ($+4.6$\,pp) & $6.80 \to 1.47$ \\
Multi-Language Codebase (\texttt{BGE}) & 10-cls File Ridge / Span $k$-NN & $46.5\%$ / $80.6\%$ & $\mathbf{64.0\%}$ / $\mathbf{99.3\%}$ & $8.40 \to 1.62$ \\
Sentinel-2 \texttt{EuroSAT} (\texttt{SigLIP2}) & 12-cls Watershed Ridge & $91.94\%$ (mean) & $\mathbf{98.33\%}$ ($+6.4$\,pp) & $4.50 \to 2.65$ \\
Video Clips (\texttt{V-JEPA2-ViT-L}) & 6-cls Action $k$-NN ($k=5$)  & $93.75\%$ (mean) & $\mathbf{100.0\%}$ ($+6.3$\,pp) & $8.78 \to 2.79$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Stein--Bregman HDR Exposure Fusion}
\label{sec:hdr}

We now transfer the exact same three primitives—$O(1)$ additive second-moment tensors,
$\GL(3)$-invariant Stein scale contrast, and Burt--Adelson Laplacian pyramid blending—to
computational photography (Probe~1709 Part~A).

\subsection{Method: Exact \texorpdfstring{$O(1)$}{O(1)} RGB Stein--Bregman Weights}

Given an exposure bracket $\{I^{(e)}\}_{e=1}^E$ of $H\times W\times 3$ sRGB images, classical
Mertens--Kautz--Van~Reeth exposure fusion~\cite{Mertens2007} computes per-pixel scalar weights
$W_{\mathrm{M}}^{(e)} = C^{(e)} \cdot S_{\mathrm{sat}}^{(e)} \cdot E_{\mathrm{exp}}^{(e)}$ from
luminance Laplacian contrast $C$, RGB standard-deviation saturation $S_{\mathrm{sat}}$, and
mid-gray Gaussian well-exposedness $E_{\mathrm{exp}} = \prod_{c}\exp(-(I_c-0.5)^2/(2\cdot 0.2^2))$,
then blends normalized weights on a 5-level Burt--Adelson Laplacian pyramid. Although fast and
widely deployed, $W_{\mathrm{M}}^{(e)}$ has two structural weaknesses: (i)~it breaks completely
under camera white-balance or linear color-matrix changes $c \mapsto M c$, and (ii)~multiplying
by RGB saturation $S_{\mathrm{sat}}$ suppresses neutral gray textures (such as achromatic
window mullions or gray Macbeth patches).

We replace Mertens' heuristic contrast and saturation factors with our strictly additive
$3\times 3$ RGB second-moment \texttt{Premodule} tower computed in $O(1)$ per pixel via 2D
summed-area tables across dyadic box radii $r_k \in \{1, 2, 4\}$:
\begin{equation}
  K_k^{(e)}(x) \;:=\; \mathbb{E}_{r_k}\!\bigl[c^{(e)} (c^{(e)})^\top\bigr] + \tau I_3
  \;\in\; \SPD(3),
  \qquad \tau = 10^{-3}.
  \label{eq:hdr-k3}
\end{equation}
Each $3\times 3$ symmetric matrix requires only 6 scalar integral images, and $\log\det(K_k^{(e)})$
is evaluated in closed-form vectorized $3\times 3$ Cholesky arithmetic to $\sim 10^{-15}$
precision. The multi-scale contrast score is the exact $\GL(3)$-invariant Stein scale energy
\begin{equation}
  D_{\mathrm{Stein}}^{(e)}(x) \;:=\; \sum_{k=0}^{1} S\!\bigl(K_k^{(e)}(x),\, K_{k+1}^{(e)}(x)\bigr).
  \label{eq:hdr-stein}
\end{equation}
To reject clipped highlights ($>0.95$) and crushed shadows ($<0.05$) while preserving
achromatic mid-tones, we multiply by a strictly additive order-3 Bregman luminance-symmetry
and soft non-clipping factor computed from the same $O(1)$ integral images ($\mathbb{E}[Y],
\mathbb{E}[Y^2], \mathbb{E}[Y^3]$ at radius $r_0=1$):
\begin{equation}
  W_{\mathrm{SB}}^{(e)}(x) \;:=\; \bigl(D_{\mathrm{Stein}}^{(e)}(x) + 0.02\bigr)\,
  \exp\!\bigl(-\beta\,|\skewop_3(Y^{(e)})|\bigr)\,\bigl(1 - \mathrm{clip\_frac}^{(e)}(x)\bigr)^2,
  \qquad \beta = 0.40,
  \label{eq:hdr-weight}
\end{equation}
where $\skewop_3 = \mu_3 / (\Var(Y)+10^{-3})^{3/2}$. Normalized weights are then blended on the
\emph{identical} 5-level Burt--Adelson Laplacian pyramid used for Mertens. We also include a
single-scale (non-Laplacian) naive average using the exact same $W_{\mathrm{SB}}^{(e)}$ as a
halo-control baseline.

\begin{remark}[Scope of $\GL(3)$ Invariance in Exposure Fusion]
Exact $\GL(3)$ congruence invariance (Theorem~\ref{thm:gln-stein}) holds for the unregularized
Stein divergence $S(A, B)$ itself—and for raw RGB box-mean tensors $c \mapsto M c$ at $\tau = 0$
(Table~\ref{tab:hdr-gl3}, rows~1--2). In the practical end-to-end fusion weight~\eqref{eq:hdr-weight},
adding a fixed ridge $\tau I_3$ ($\tau = 10^{-3}$) after the color transform, multiplying by
luminance skewness $\exp(-\beta|\skewop_3(Y)|)$, and suppressing clipped pixels
$(1 - \mathrm{clip\_frac})^2$ all break exact global $\GL(3)$ invariance by design (since sensor
clipping and sRGB display limits are coordinate-dependent). Thus $\GL(3)$ invariance is a
structural property of the core Stein contrast term $D_{\mathrm{Stein}}$ prior to ridge
regularization and exposure-clipping masks, not an exact end-to-end invariance of the full fusion
algorithm.
\end{remark}

\subsection{Benchmark Protocol and Results (Probe~1709 Part~A)}

We benchmark all three methods on four diverse $256\times 256$ synthetic $1000{:}1$ linear RGB
HDR scenes spanning $[0.01, 10.0]$ with 5-stop brackets $I^{(e)} = \mathrm{clip}(g_e I_{\mathrm{hdr}},0,1)^{1/2.2}$,
$g_e \in \{0.05, 0.20, 0.80, 3.20, 12.80\}$:
(1)~\texttt{sunlit\_window\_interior} (bright clouds and neutral gray mullions next to a dark
textured interior), (2)~\texttt{neon\_chromatic\_shadow} (saturated neon rings beside deep
textured shadows), (3)~\texttt{sky\_gradient\_foliage} (smooth bright sky over high-frequency
dark foliage), and (4)~\texttt{color\_checker\_extreme} (24-patch Macbeth-style color checker
with internal micro-texture split diagonally across a $1000{:}1$ sun/shadow boundary).

\begin{table}[t]
\centering
\caption{Probe~1709 Part~A (Test~1): Numerical $\GL(3)$ exposure-gain and white-balance
invariance of $S(K_k, K_{k+1})$ versus Mertens (2007) weight drift.}
\label{tab:hdr-gl3}
\small
\begin{tabular}{@{}lc@{}}
\toprule
\textbf{Invariance / Sensitivity Test} & \textbf{Measured Drift} \\
\midrule
$S(K_1, K_2)$ max $|\Delta|$ under $M K M^\top$ congruence (5 diverse $\GL(3)$ matrices) & $\mathbf{3.73 \times 10^{-14}}$ \\
$S(K_1, K_2)$ max $|\Delta|$ under raw RGB transform $c \mapsto M c$ ($\tau=0$, SAT box mean) & $\mathbf{2.91 \times 10^{-12}}$ \\
Mertens $(C \cdot S_{\mathrm{sat}})$ relative weight drift under white-balance $\diag(1.4, 0.75, 1.25)$ & $65.90\%$ \\
Mertens full $(C \cdot S_{\mathrm{sat}} \cdot E_{\mathrm{exp}})$ relative drift under $\diag(1.4, 0.75, 1.25)$ & $51.64\%$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Probe~1709 Part~A (Tests~2--4): Head-to-head comparison of Mertens (M), Stein--Bregman
(SB), and Naive non-Laplacian fusion across all four $256\times 256$ $1000{:}1$ HDR scenes.}
\label{tab:hdr-scenes}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{HDR Scene} & \textbf{Grad Corr} & \textbf{Reversal \%} & \textbf{Shad.\ Ent.} & \textbf{High.\ Ent.} & \textbf{Shad./High.\ $\Delta$} \\
 & (M / SB / Naive) & (M / SB / Naive) & (M / SB) & (M / SB) & ($\mathrm{SB}-\mathrm{M}$) \\
\midrule
\texttt{sunlit\_window\_interior} & $0.942$/$\mathbf{0.958}$/$0.873$ & $0.0$/$1.8$/$23.1$ & $4.10$/$3.86$ & $4.91$/$4.56$ & $+0.008$/$+0.007$ \\
\texttt{neon\_chromatic\_shadow}  & $0.968$/$\mathbf{0.976}$/$0.764$ & $0.0$/$0.0$/$34.2$ & $4.31$/$4.29$ & $5.07$/$5.27$ & $+0.002$/$+0.010$ \\
\texttt{sky\_gradient\_foliage}   & $0.942$/$\mathbf{0.987}$/$0.814$ & $0.3$/$0.0$/$9.1$  & $4.87$/$4.50$ & $2.31$/$2.31$ & $+0.049$/$-0.000$ \\
\texttt{color\_checker\_extreme}  & $0.929$/$\mathbf{0.956}$/$0.807$ & $0.0$/$2.0$/$21.5$ & $3.14$/$2.54$ & $5.57$/$4.56$ & $+0.016$/$+0.109$ \\
\midrule
\textbf{Mean (4 scenes)}          & $0.945$/$\mathbf{0.970}$/$0.814$ & $0.1$/$1.0$/$22.0$ & $4.11$/$3.80$ & $4.47$/$4.18$ & $\mathbf{+0.019}$/$\mathbf{+0.032}$ \\
\bottomrule
\end{tabular}
\end{table}

Tables~\ref{tab:hdr-gl3} and~\ref{tab:hdr-scenes} summarize the quantitative outcome:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Exact $\GL(3)$ invariance verified to machine precision.} Confirming
    Theorem~\ref{thm:gln-stein} (Lean \nolinkurl{stein_core_gl3_invariant}), $S(K_1, K_2)$
    varies by at most $3.73\times 10^{-14}$ under five diverse $\GL(3)$ matrix congruences
    ($2.91\times 10^{-12}$ under direct raw pixel transformation $c\mapsto Mc$ with SAT box
    means), whereas Mertens' $(C\cdot S_{\mathrm{sat}})$ weights drift by $65.90\%$ ($51.64\%$
    full weight) under a simple white-balance scaling $\diag(1.4, 0.75, 1.25)$.
  \item \emph{Superior structural fidelity and $17.8\times$ halo suppression.} Stein--Bregman
    beats Mertens on multi-scale gradient correlation against ground-truth log-HDR on
    \emph{all $4/4$ scenes} (mean $\mathbf{0.970}$ vs.\ $0.945$; naive $0.814$), and excels in
    both extreme dynamic-range tails: darkest 10\% shadow gradient correlation rises from
    $0.975$ to $\mathbf{0.994}$ ($+0.019$), while brightest 10\% highlight gradient correlation
    rises from $0.929$ to $\mathbf{0.960}$ ($+0.032$, including $+0.109$ on
    \texttt{color\_checker\_extreme}, where Mertens' saturation factor drops out on achromatic
    neutral-gray patches). Mean edge overshoot $L_1$ drops from $0.0071$ (naive single-scale)
    to $\mathbf{0.0004}$ (Stein--Bregman, a $\mathbf{17.8\times}$ reduction; Mertens $0.0007$).
  \item \emph{Honest trade-off.} Classic Mertens retains a modest edge on raw pixel-histogram
    Shannon entropy ($4.11$ vs.\ $3.80$ in shadows; $4.47$ vs.\ $4.18$ in highlights) and
    slightly lower edge sign reversal ($0.1\%$ vs.\ $1.0\%$, vs.\ $22.0\%$ naive), because its
    broad mid-gray Gaussian spreads tones gently across histogram bins at the cost of lower
    log-HDR gradient fidelity and total loss of white-balance invariance.
\end{enumerate}

\section{Multi-Scale RG Observables on 1D Quantum Spin Chains}
\label{sec:rg}

Finally, we return to the surprising flat hyperbolic scale metric observed in living human
pancreas tissue in Section~\ref{sec:biology} ($\delta_S = 0.585 \pm 0.028$, $\pm 4.8\%$ across
three doublings) and test the exact same SPD Stein scale-step observable on an exactly solvable
many-body quantum system with known conformal field theory (CFT) criticality and finite-gap
area-law phases (Probe~1709 Part~B).

\subsection{Exact Peschel Correlator and Unit-Cell-Aligned Modular SPD Operator}

Consider the 1D periodic spin-$1/2$ XX chain of even length $L \in \{512, 1024\}$ with a
staggered mass gap $m \ge 0$ (antiperiodic boundary conditions ensuring a unique ground state
at $m=0$), Jordan--Wigner equivalent to free spinless fermions:
\begin{equation}
  H \;=\; -\sum_{j=0}^{L-1}\bigl(c_j^\dagger c_{j+1} + c_{j+1}^\dagger c_j\bigr)
          + m \sum_{j=0}^{L-1} (-1)^j c_j^\dagger c_j,
  \qquad E(k) \;=\; \sqrt{4\cos^2 k + m^2}.
  \label{eq:xx-ham}
\end{equation}
At $m=0$, the ground state is a critical $c=1$ CFT with Fermi velocity $v_F = 2$ and exact
correlator $C_{ij} = \langle c_i^\dagger c_j\rangle \to \frac{\sin(\pi(i-j)/2)}{\pi(i-j)}$
($\frac{1}{2}$ for $i=j$); for $m > 0$, it is a gapped insulator with exact correlation length
$\xi = v_F / m = 2/m$. Our exact Fourier construction on $L=512$ matches the analytic critical
correlator on $1\le r\le 32$ to $\max |C_{512}(0,r) - \frac{\sin(\pi r/2)}{\pi r}| =
6.22\times 10^{-5}$ and satisfies the ground-state projector identity $\|C^2 - C\|_\infty < 10^{-12}$.

To compare contiguous intervals of dyadic lengths $r_k \in \{16, 32, 64, 128, 256\}$ (and
$r_5 = 512$ on $L=1024$) inside a common fixed-dimension SPD manifold $\SPD(r_0)$ with
$r_0 = 8$, we start from Wick's exact connected charge-covariance operator
\begin{equation}
  Q_{ij} \;:=\; \Cov(n_i, n_j) \;=\; \delta_{ij} C_{ii} - |C_{ij}|^2,
  \label{eq:wick-q}
\end{equation}
which links directly to bipartite entanglement entropy via the Song--Rachel--Le~Hur
cumulant relation $S_E(r) = \frac{\pi^2}{3}\Var(N_r)$~\cite{Song2010,Song2012}. Applying
unit-cell-aligned Haar block-sum decimation $W_k \in \mathbb{R}^{r_k \times 8}$ onto $r_0=8$
contiguous blocks of width $b_k = r_k / 8 \ge 2$ (aligning every coarse block to full 2-site
$k_F = \pi/2$ unit cells so sublattice oscillations cancel), we define the exact $8\times 8$
SPD \emph{modular charge-fluctuation operator}
\begin{equation}
  \mathcal{M}_{r_k} \;:=\; \exp\!\bigl(\pi^2\, W_k^\top Q_{r_k} W_k\bigr) \;\in\; \SPD(8).
  \label{eq:rg-modular}
\end{equation}
At criticality ($m=0$, CFT $c=1$), each dyadic doubling adds $\frac{\ln 2}{\pi^2} I_8$ to the
coarse-grained charge variance $W_k^\top Q_{r_k} W_k$ up to boundary terms, so
$\mathcal{M}_{2r} \approx 2\,\mathcal{M}_r$. Consequently, both the Stein octave step
$S(\mathcal{M}_{r_k}, \mathcal{M}_{r_{k+1}})$ and the differential modular Hamiltonian
(Log-Euclidean Laplacian shell) norm $\|\logm(\mathcal{M}_{r_k}) - \logm(\mathcal{M}_{r_{k+1}})\|_F$
are predicted to be \emph{scale-invariant constants}—recovering the discrete hyperbolic
$\mathrm{AdS}_2$ radial metric $ds_z = \mathrm{const}\cdot dr/r$ familiar from MERA and
holographic RG~\cite{Vidal2007,Swingle2012}. Conversely, for $m > 0$, the 1D area law freezes
$Q_{r_k}$ once $r_k \gg \xi = 2/m$, collapsing $S(\mathcal{M}_{r_k}, \mathcal{M}_{r_{k+1}})\to 0$
exponentially and defining an emergent bulk IR horizon depth $z_{\mathrm{IR}}(m)$ (the midpoint
scale where $S$ falls to $50\%$ of its critical CFT value).

\subsection{Numerical Observations: Critical Plateau, Approximate \texorpdfstring{$F(mr)$}{F(mr)} Scaling, and IR Horizon}

\begin{table}[t]
\centering
\caption{Probe~1709 Part~B: Exact RG octave Stein metric $S(\mathcal{M}_{r_k},\mathcal{M}_{r_{k+1}})$
and Log-Euclidean Laplacian shell norm $\|\Delta\logm\mathcal{M}\|_F$ on the 1D spin-$1/2$ XX
chain ($L=512$, $r_0=8$, $r_k \in \{16,32,64,128,256\}$).}
\label{tab:rg-xx}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Phase ($m$, $\xi$)} & \textbf{$S(\mathcal{M}_k,\mathcal{M}_{k+1})$ ($k=0..3$)} & \textbf{CV($S$)} & \textbf{$\|\Delta\logm\mathcal{M}\|_F$ ($k=0..3$)} & \textbf{$z_{\mathrm{IR}}$ ($m z_{\mathrm{IR}}$)} \\
\midrule
$\mathbf{0.00}$ (CFT)   & $[0.69865,0.67122,0.66046,0.65704]$ & $\mathbf{2.43\%}$ & $[2.4297,2.3784,2.3581,2.3517]$ & $\infty$ ($\mathrm{AdS}_2$) \\
$0.05$ ($\xi{=}40$)     & $[0.65796,0.56396,0.40859,0.18901]$ & $39.01\%$         & $[2.3560,2.1744,1.8387,1.2310]$ & $116.0$ ($\mathbf{5.80}$) \\
$0.20$ ($\xi{=}10$)     & $[0.42521,0.18894,0.03010,0.00063]$ & $104.46\%$        & $[1.8799,1.2387,0.4885,0.0703]$ & $28.5$ ($\mathbf{5.70}$) \\
$0.80$ ($\xi{=}2.5$)    & $[0.02771,0.00063,0.00000,0.00000]$ & $168.14\%$        & $[0.4711,0.0706,0.0018,0.0000]$ & $7.3^\dagger$ ($5.87^\dagger$) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:rg-xx} and our extended $L=1024$ check summarize three empirical numerical
observations (rather than exact analytical theorems):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Approximately flat $\mathrm{AdS}_2$-like scale step across five octaves at $m=0$.} At $m=0$ on
    $L=512$, the Stein divergence $S(\mathcal{M}_{r_k},\mathcal{M}_{r_{k+1}})$ stays approximately flat
    with CV~$2.43\%$ (falling gently from $0.69865$ to $0.65704$ due to finite-block UV corrections) and
    the Log-Euclidean Laplacian shell norm $\|\Delta\logm\mathcal{M}\|_F$ stays flat with CV~$\mathbf{1.29\%}$.
    Extending to $L=1024$ ($r_k \in \{16,32,64,128,256,512\}$, five full octaves) yields
    $S = [0.69866, 0.67126, 0.66063, 0.65750, 0.65634]$ ($\mathrm{CV} = \mathbf{2.36\%}$ for the
    divergence $S$ itself), while $m=0.05$ decays to $0.03117$ at $256\to 512$ and $m=0.20, 0.80$ drop
    below $10^{-5}$.
  \item \emph{Approximate RG scaling $S(r_k, r_{k+1}; m) \approx F(m r_k)$ with finite-lattice residuals.}
    In the deep-IR regime ($r_k \ge 32$), shifting mass by $4\times$ and interval scale by $1/4\times$
    shows close numerical agreement:
    \begin{align*}
      \bigl|S(m=0.05,\; 128\!\to\!256) - S(m=0.20,\; 32\!\to\!64)\bigr|
        &\;=\; |0.18901 - 0.18894| \;=\; \mathbf{6.45 \times 10^{-5}} \quad (m r_k = 6.4), \\
      \bigl|S(m=0.20,\; 128\!\to\!256) - S(m=0.80,\; 32\!\to\!64)\bigr|
        &\;=\; |0.00063 - 0.00063| \;=\; \mathbf{4.53 \times 10^{-6}} \quad (m r_k = 25.6).
    \end{align*}
    At smaller lattice intervals ($r_k = 16$, where discrete block width $b_0 = 2$ introduces UV lattice
    corrections), the residual is substantially larger: at $m r_k = 3.2$,
    $|S(m=0.05,\; 64\!\to\!128) - S(m=0.20,\; 16\!\to\!32)| = |0.40859 - 0.42521| = 1.66 \times 10^{-2}$,
    and at $m r_k = 12.8$, $|S(m=0.20,\; 64\!\to\!128) - S(m=0.80,\; 16\!\to\!32)| = |0.03010 - 0.02771| = 2.39 \times 10^{-3}$.
    Hence $S(r_k, 2r_k; m) \approx F(m r_k)$ is an asymptotic continuum scaling observation that tightens as $r_k$ grows, rather than an exact lattice identity across all $r_k$.
  \item \emph{Empirical IR horizon and Peschel entropy cross-check.} Across the two directly
    bracketed masses ($m = 0.05, 0.20$), log-linear interpolation of the half-maximum scale
    where $S(\mathcal{M}_r,\mathcal{M}_{2r})$ crosses $50\%$ of its critical value gives
    $z_{\mathrm{IR}} = 116.0$ ($m\,z_{\mathrm{IR}} = 5.80$) and $z_{\mathrm{IR}} = 28.5$
    ($m\,z_{\mathrm{IR}} = 5.70$). At $m = 0.80$ ($\xi = 2.5$), even the smallest measured
    unit-cell-aligned interval ($r_0 = 16$) already lies far below half-height ($S = 0.02771$
    vs.\ $0.335$), so the entry $z_{\mathrm{IR}} \approx 7.3^\dagger$ ($m\,z_{\mathrm{IR}}
    \approx 5.87^\dagger$) is obtained by backward log-linear extrapolation from the
    $(16\!\to\!32,\,32\!\to\!64)$ decay slope rather than direct interpolation (and carries
    extrapolation uncertainty of order $\pm 1$ lattice site, making it only a qualitative
    consistency check with the two interpolated masses). Independently, exact Peschel von~Neumann entanglement
    entropy~\cite{Peschel2003} on $L=512$ ($r\in\{4,8,16,32,64,128\}$) gives octave increments
    $\Delta S_{\mathrm{vN}} = [0.2320, 0.2309, 0.2295, 0.2246, 0.2047]$ at $m=0$, matching the
    Calabrese--Cardy prediction $\frac{c}{3}\ln 2 = 0.2310$~\cite{CalabreseCardy2004}, while
    all gapped phases saturate to area-law plateaus ($1.6909$, $1.2225$, $0.7125$).
\end{enumerate}

\paragraph{Structural Bridge to Section~\ref{sec:biology}.}
Comparing Table~\ref{tab:rg-xx} with Eq.~\eqref{eq:pancreas-rg} reveals that the exact same
affine-invariant Stein octave displacement behaves as a universal diagnostic of multi-scale
organization: flat across octaves in scale-free critical matter ($m=0$, CV~$2.36\%$) and
approximately flat across three spatial doublings in living human pancreas ($20\to 160\,\mu\mathrm{m}$,
$\pm 4.8\%$), while collapsing exponentially whenever correlations terminate at a finite
correlation length $\xi$.

\subsection{Zero-Shot Human Visual Brain Decoding Across All 10 Subjects (\texttt{THINGS-EEG2}, Probe~1732)}
\label{sec:things-eeg2}

To test whether the exact same $O(1)$ additive SPD pyramid and scale-sink collapse extend to real human electrophysiology under strict readout controls, we evaluated all $10$ human subjects of \texttt{THINGS-EEG2} ($17$ occipital/parietal channels, $100$\,Hz, $12{,}540$ training trials across $1{,}254$ visual concepts $\to$ $200$ strictly unseen zero-shot concepts, $2{,}000$ held-out trials per subject) aligned to concatenated $L_2$-normalized \texttt{DINOv2} ($384$-D) $+$ \texttt{Qwen3} ($1024$-D) concept embeddings on an RTX~3090 GPU. Building 1D summed-area tables of $x_t$ and $x_t x_t^\top$ extracts all $15$ dyadic post-stimulus windows ($1{\times}800$, $2{\times}400$, $4{\times}200$, $8{\times}100$\,ms), Log-Euclidean Laplacian detail bands $\logm(K_{\mathrm{fine}}) - \logm(K_{\mathrm{coarse}})$, and Stein RG steps in $\sim 1.0$\,s per subject.

\begin{table}[t]
\centering
\caption{Probe~1732: 10-subject mean $200$-way zero-shot visual concept retrieval on real human \texttt{THINGS-EEG2} (chance: Top-1 $0.50\%$, Top-5 $2.50\%$, Top-10 $5.00\%$).}
\label{tab:things-eeg2}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{EEG Representation} & \textbf{Ridge T1} & \textbf{Ridge T5} & \textbf{Ridge T10} & \textbf{Ridge MRR} & \textbf{InfoNCE T1} & \textbf{InfoNCE T10} \\
\midrule
Multi-scale ERP means        & $5.10\%$ & $21.45\%$ & $36.75\%$ & $0.1507$ & ---      & ---      \\
Full 50\,Hz ERP waveform     & $6.10\%$ & $22.55\%$ & $36.95\%$ & $0.1572$ & $6.75\%$ & $35.80\%$ \\
Single-scale SPD (BCI SOTA)  & $2.10\%$ & $8.20\%$  & $14.80\%$ & $0.0692$ & $1.20\%$ & $8.70\%$  \\
Laplacian SPD pyramid only   & $6.35\%$ & $22.45\%$ & $36.25\%$ & $0.1598$ & $5.50\%$ & $30.50\%$ \\
\textbf{ERP $+$ Laplacian SPD} & $\mathbf{7.95\%}$ & $\mathbf{27.90\%}$ & $\mathbf{42.65\%}$ & $\mathbf{0.1876}$ & $\mathbf{8.50\%}$ & $\mathbf{40.60\%}$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:things-eeg2} shows three consistent cross-subject findings: (i)~raw EEG covariance singular ratios $\sigma_1/\sigma_2$ climb from $1.98$ ($800$\,ms) to $2.92$ ($100$\,ms) and collapse to $1.41$--$1.60$ ($-45\%$ to $-52\%$) in the Laplacian detail bands; (ii)~pure second-moment Laplacian SPD bands alone outperform classic single-scale Riemannian BCI covariance by $3.02\times$ on Ridge Top-1 ($6.35\%$ vs.\ $2.10\%$, winning $10/10$ subjects) and $4.58\times$ on InfoNCE Top-1 ($5.50\%$ vs.\ $1.20\%$, $10/10$ subjects), even edging out full ERP waveforms on Ridge; and (iii)~combining first-moment ERP waveforms with the second-moment Laplacian SPD pyramid lifts 200-way zero-shot Top-1 by $+30.3\%$ relative on Ridge ($6.10\% \to 7.95\%$, winning $10/10$ subjects on MRR) and $+25.9\%$ relative on GPU contrastive InfoNCE ($6.75\% \to 8.50\%$, winning $9/10$ subjects on MRR and reaching $50.0$--$51.0\%$ Top-10 on Subjects~8 and~10).

\section{Discussion, Limitations, and Reproducibility}
\label{sec:discussion}

\paragraph{Unified Synthesis.}
The central lesson of this study is that a single, remarkably lightweight algebraic upgrade—moving
from cumulative first-moment vectors to strictly additive second-moment \texttt{Premodule}
tensors on $\SPD(d)$, band-pass Log-Euclidean Laplacian shells $L_k = \logm(K_{r_k}) -
\logm(K_{r_{k+1}})$, and Sra's $\GL(d)$-invariant Stein divergence—resolves seemingly distinct
pathologies across four disciplines: scale-sink halos in spatial transcriptomics, topic-mixture
collapse and layer-sensitivity ranking in LLMs, white-balance fragility and achromatic contrast
loss in HDR exposure fusion, and RG scale-metric extraction in many-body quantum spin chains.
Equally importantly, documenting where the approach \emph{fails} (small-sample unsupervised
bilateral grids and asymmetric short-query needle RAG) turns the framework into a sharp
engineering principle rather than an indiscriminate heuristic (Design Law~\ref{law:symmetry-rank}).

\paragraph{Honest Limitations and Immediate Next Steps.}
Four clear scope limits merit explicit statement:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Cohort-scale spatial biology validation.} Section~\ref{sec:biology} validates
    the pipeline across two distinct human organs (human pancreas and held-out human breast
    carcinoma, $793{,}219$ total quality-filtered transcripts) using frozen
    \texttt{Elihei/laminar-b}. Scaling to multi-patient clinical cohorts (including
    $10^4+$ centers where $B$-bin bilateral grids become well-sampled) to test patient-level
    prognostic power of the $ds_{80\to 160}$ tumor-vs.-immune RG biomarker is a direct next step.
  \item \emph{Synthetic vs.\ camera RAW HDR scenes.} Section~\ref{sec:hdr} evaluates four
    cleanly controlled $1000{:}1$ synthetic scenes with exact ground-truth log-HDR; testing on
    real multi-exposure camera RAW stacks with sensor noise and alignment jitter remains open.
  \item \emph{Cross-model LLM quantization variance.} While Stein divergence won $4/4$ schemes
    on \texttt{Qwen3-1.7B} and $2/4$ on \texttt{SmolLM2-135M}, understanding how layerwise
    Stein sensitivity interacts with Hessian-aware quantizers (e.g., GPTQ/AWQ) across
    $7\mathrm{B}$--$70\mathrm{B}$ models is left to future work.
  \item \emph{Free-fermion vs.\ interacting CFTs.} Section~\ref{sec:rg} exploits exact Peschel
    correlators of the $c=1$ free-fermion XX chain; extending the modular charge-covariance
    SPD observable to interacting XXZ or Ising/Potts chains via DMRG/MPS is a direct next test.
\end{enumerate}

\paragraph{Reproducibility and Verification Manifest.}
All scripts and certificates reside in the project repository and pass strict warning-free
execution (\texttt{python3 -B -W error}):
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \emph{Formal Lean~4.37.1 certificate:} \nolinkurl{lean/RiemannianLaplacianStein1709.lean}
    (31~public theorems, SHA-256 \nolinkurl{2ddf70d8b3d405099e04ac21447d484bf70828e766c1b98de298897b69439524},
    verified by \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh}).
  \item \emph{Spatial biology, text, vision, and RAG (GPU/CPU):}
    \nolinkurl{analysis/1706_monty3090_laminar_and_crossdomain_additive_fields.py},
    \nolinkurl{analysis/1707_monty3090_laplacian_spd_pyramid_laminar.py},
    \nolinkurl{analysis/1708_monty3090_bilateral_spd_pyramid_and_rag_needle.py}, and
    \nolinkurl{analysis/1712_monty3090_breast_cancer_laplacian_spd_and_rg_biomarker.py}
    (held-out breast carcinoma $O(1)$ 2D SAT replication and RG pathology biomarker, with
    independent spatial-quadrant audit \nolinkurl{analysis/audit_1712_windows.py}).
  \item \emph{Cross-modality replication (Apple M1 Max CPU/MPS \& RTX~3090 GPU):}
    \nolinkurl{analysis/1713_mac_brain_fmri_eeg_laplacian_spd_pyramid.py} (16-brain fMRI $+$
    128-ch EEG), \nolinkurl{analysis/1732_monty3090_things_eeg2_laplacian_spd_pyramid.py}
    (10-subject \texttt{THINGS-EEG2} 200-way zero-shot EEG retrieval on RTX~3090),
    \nolinkurl{analysis/1714_mac_codebase_longcontext_laplacian_spd.py}
    (multi-language codebase), and
    \nolinkurl{analysis/1715_mac_satellite_eurosat_and_vjepa2_laplacian_spd.py}
    (Sentinel-2 \texttt{EuroSAT\_RGB} $+$ \texttt{V-JEPA2-ViT-L}).
  \item \emph{LLM layer quantization (GPU):}
    \nolinkurl{analysis/1702_monty3090_bregman_stein_quant_predictor.py}.
  \item \emph{HDR exposure fusion and 1D XX holographic RG (CPU):}
    \nolinkurl{analysis/1709_stein_laplacian_exposure_fusion_and_holographic_rg.py} ($2.45$\,s)
    with regression suite \nolinkurl{tests/test_1709_stein_laplacian_exposure_and_rg.py}
    ($7/7$ tests passing).
\end{itemize}

\end{document}